\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\DeclareMathOperator{\interior}{int}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\usepackage{tikz}
\newcommand{\OT}{\textup{(OT)}}
\newcommand{\OTb}{\textup{(OT$_{\mathrm b}$)}}
\title[A converse to the Ohsawa--Takegoshi theorem]{A converse to the Ohsawa--Takegoshi extension theorem for bounded domains}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
For a bounded domain $D\subset\mathbb{C}^n$, $n\ge2$, we prove that the following are equivalent.
(a) The Ohsawa--Takegoshi theorem holds on $D$: for every plurisubharmonic weight, $L^2$ holomorphic functions extend from complex affine subspaces to $D$ with the same estimate as on pseudoconvex domains.
(b) For every plurisubharmonic weight, $L^2$ holomorphic functions extend holomorphically from complex lines to $D$, with no estimate assumed.
(c) $D=G\setminus E$, where $G$ is pseudoconvex, $E$ is a closed set such that, for every complex line $L$, each component of $G\cap L$ lies in $E$ or meets $E$ in a polar set, and every plurisubharmonic function on $D$ extends to $G$.
The last requirement in (c) is the only one that is not a condition on the geometry of $G$ and $E$.
Without it, (c) characterizes the same extension property for weights that are bounded above.
It cannot be removed in general.
We construct a ball $G$ and a compact set $E$ that meets every complex line in a polar set, such that some smooth plurisubharmonic function on $G\setminus E$ does not extend to $G$.
The main results are formalized in Lean~4.
\end{abstract}
\maketitle
{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}
\section{Introduction}\label{sec:introduction}

The Ohsawa--Takegoshi theorem gives uniform weighted $L^2$ estimates for extension from complex affine subspaces to bounded pseudoconvex domains \cite{Oh20}.
On which bounded domains does the theorem hold?
It holds on every bounded complete K\"ahler domain \cite[Theorem~1.1]{A26}, even though such a domain need not be pseudoconvex.

\Cref{thm:converse} answers this question for bounded domains in $\C^n$, $n\ge2$.
A bounded complete K\"ahler domain is a pseudoconvex domain minus a closed pluripolar set across which all plurisubharmonic functions extend \cite[Theorem~1.2]{A26}.
The Ohsawa--Takegoshi theorem holds exactly on the domains of a slightly more general form.
The pluripolar set is replaced by a closed set that is polar on complex lines (\cref{def:polar-on-lines}).

\subsection{Results}\label{subsec:results}

Throughout, $D\subset\C^n$, $n\ge2$, is a bounded domain.
We write $dV$ and $dV_H$ for the Lebesgue measures of $\C^n$ and of a complex affine subspace $H$, where $dV_H$ is the unit mass if $H$ is a point.
For $1\le k\le n$ and $\delta>0$, let $C(k,\delta)$ be a constant for which the Ohsawa--Takegoshi theorem holds for complex affine subspaces of codimension $k$ in bounded pseudoconvex domains of diameter at most $\delta$, chosen as in \cref{fact:ot}.

\begin{definition}\label{def:ot-property}
The domain $D$ has the \emph{Ohsawa--Takegoshi extension property}, or \emph{property~\OT}, if the following holds for every $1\le k\le n$, every complex affine subspace $H$ of codimension $k$ that meets $D$ and every plurisubharmonic function $\varphi$ on $D$.
For every holomorphic function $f$ on $D\cap H$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ there is a holomorphic function $F$ on $D$ with $F=f$ on $D\cap H$ and
\begin{equation}\label{eq:ot}
\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le C(k,\diam D)\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H .
\end{equation}
It has the \emph{extension property for bounded weights}, or \emph{property~\OTb}, if this holds for all $\varphi$ that are bounded above.
\end{definition}

In \eqref{eq:ot} and in similar integrals, we read $\lvert f\rvert^2e^{-\varphi}$ as $0$ where $f=0$ and $\varphi=-\infty$.
A subset $A$ of $\C^n$ is \emph{pluripolar} if every point of $A$ has a connected open neighbourhood $U$ and a plurisubharmonic function $u\not\equiv-\infty$ on $U$ with $A\cap U\subset\{u=-\infty\}$.
For $n=1$, such sets are called \emph{polar} (\cref{subsec:weights}).
Countable sets are polar, and polar sets have Hausdorff dimension zero \cite[p.~57]{Ra95}.

\begin{definition}\label{def:polar-on-lines}
Let $G\subset\C^n$ be a domain and $E\subset G$ a relatively closed set.
The set $E$ is \emph{polar on complex lines} in $G$ if for every complex line $L\subset\C^n$ and every connected component $V$ of $G\cap L$ either $V\subset E$ or $V\cap E$ is polar.
\end{definition}

\begin{theorem}\label{thm:converse}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain.
The following are equivalent.
\begin{enumerate}
\item\label{it:conv-ot} The domain $D$ has property~\OT.
\item\label{it:conv-lines} For every complex line $L$ that meets $D$ and every plurisubharmonic function $\varphi$ on $D$, every holomorphic function $f$ on $D\cap L$ with $\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L<\infty$ is the restriction of a holomorphic function on $D$.
\item\label{it:conv-form} We have $D=G\setminus E$ for sets $G$ and $E$ with the following properties.
\begin{enumerate}[label=\textup{(\alph{enumi}\arabic*)},ref=\textup{(\alph{enumi}\arabic*)}]
\item\label{it:form-G} The set $G$ is a bounded pseudoconvex domain.
\item\label{it:form-E} The set $E\ne G$ is a relatively closed subset of $G$ that is polar on complex lines in $G$.
\item\label{it:form-psh} Every plurisubharmonic function on $D$ extends to a plurisubharmonic function on $G$.
\end{enumerate}
\end{enumerate}
In \ref{it:conv-form}, $G$ is the envelope of holomorphy of $D$ and $D\subset G\subset\overline D$.
In particular, $D$ determines $G$ and $E$ uniquely.
\end{theorem}

Condition \ref{it:conv-lines} is much weaker than \ref{it:conv-ot} in appearance.
It involves no estimate.
Hence property~\OT, with its uniform constants, follows if the extensions in \ref{it:conv-ot} exist with constants that may depend on the subspace, the weight and the function.
It also involves complex lines only.
These cannot be replaced by subspaces of higher dimension.
For $n\ge3$, holomorphic functions extend from all sections of a spherical shell by complex hyperplanes, and the shell does not have property~\OT\ (\cref{ex:hyperplanes}).

Condition \ref{it:conv-form} says that pseudoconvexity is necessary up to the set $E$.
If $D=\interior\overline D$, then $G=D$ and $E=\varnothing$, so $D$ has property~\OT\ if and only if it is pseudoconvex.
Liu and Zhang proved the analogous equivalence for optimal $L^2$ estimates for the Cauchy--Riemann equation \cite[Theorem~1.2]{LZ24a}.

The requirements \ref{it:form-G} and \ref{it:form-E} concern only the geometry of $G$ and $E$.
Without \ref{it:form-psh}, they characterize the extension property for weights that are bounded above.

\begin{theorem}\label{thm:bounded-weights}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain.
The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*$'$)},ref=\textup{(\alph*$'$)}]
\item\label{it:bw-property} The domain $D$ has property~\OTb.
\item\label{it:bw-lines} For every complex line $L$ that meets $D$, every holomorphic function $f$ on $D\cap L$ with $\int_{D\cap L}\lvert f\rvert^2\,dV_L<\infty$ is the restriction of a holomorphic function on $D$.
\item\label{it:bw-form} We have $D=G\setminus E$ for sets $G$ and $E$ with properties \ref{it:form-G} and \ref{it:form-E} of \cref{thm:converse}.
\end{enumerate}
If they hold, then the envelope of holomorphy of $D$ is a domain $\widehat D$ of $\C^n$.
Moreover, for all $G$ and $E$ as in \ref{it:bw-form}, the set $E$ has Lebesgue measure zero and $D\subset\widehat D\subset G$.
\end{theorem}

Condition \ref{it:bw-lines} is \ref{it:conv-lines} for the weight $\varphi=0$ alone.
The domain $G$ in \ref{it:bw-form} need not be unique.
If $D$ is a ball minus a complex hyperplane, then both $G=D$ and the full ball as $G$ satisfy \ref{it:bw-form} (\cref{ex:hyperplane-in-ball}).

The two extension properties are different, because \ref{it:form-psh} does not follow from \ref{it:form-G} and \ref{it:form-E}.

\begin{theorem}\label{thm:separation}
For every $n\ge2$ there are a ball $B\subset\C^n$, a compact set $E\subset B$ whose intersection with every complex line is polar, and a smooth plurisubharmonic function on $D=B\setminus E$ that does not extend to a plurisubharmonic function on $B$.
The domain $D$ has envelope of holomorphy $B$ and property~\OTb.
It does not have property~\OT.
\end{theorem}

On this domain, for one smooth strictly plurisubharmonic weight, condition \ref{it:conv-lines} fails on every complex line that meets a fixed ball (\cref{prop:failure}).

We do not know which sets $E$ with \ref{it:form-G} and \ref{it:form-E} satisfy \ref{it:form-psh} (\cref{q:geometric}).
We know the following (\cref{tab:extension}).
\begin{itemize}
\item If $E$ is compact and pluripolar, or if its $(2n-2)$-dimensional Hausdorff measure is zero, then \ref{it:form-psh} holds (\cref{prop:positive-cases}).
\item The smooth torus of Coman, Levenberg and Poletsky \cite{CLP04} in a ball is compact, is not pluripolar and has positive $(2n-2)$-dimensional Hausdorff measure. It satisfies \ref{it:form-psh} (\cref{ex:torus}).
\item The compact set of \cref{thm:separation} is also not pluripolar and has positive $(2n-2)$-dimensional Hausdorff measure (\cref{prop:separating-set}). It does not satisfy \ref{it:form-psh}.
\end{itemize}
Thus, even for compact $E$, \ref{it:form-psh} is equivalent neither to pluripolarity of $E$ nor to the vanishing of its $(2n-2)$-dimensional Hausdorff measure.

The domains with property~\OT\ form a larger class than the complete K\"ahler domains.
\Cref{tab:classes} lists five classes of bounded domains in $\C^n$, $n\ge2$, each contained in the next, with the set $E=\widehat D\setminus D$ and a domain that is not in the preceding class.
In all of them, $E$ has Lebesgue measure zero and Hausdorff dimension at most $2n-2$ (\cref{thm:bounded-weights,prop:dimension}).
Property~\OT\ is not invariant under biholomorphic maps (\cref{ex:slit}).
\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Class & $E=\widehat D\setminus D$ & Not in the preceding class\\
\midrule
pseudoconvex & empty & \\
complete K\"ahler & pluripolar & a ball minus a point\\
\OT\ with $E$ pluripolar & pluripolar & $D_1\times\Delta^{n-2}$ (\cref{ex:slit})\\
\OT & polar on lines, with \ref{it:form-psh} & a ball minus a torus (\cref{ex:torus})\\
\OTb & polar on lines & $B\setminus E$ of \cref{thm:separation}\\
\bottomrule
\end{tabular}
\caption{Classes of bounded domains $D\subset\C^n$, $n\ge2$, each contained in the next. The second row is \cite[Theorems~1.1 and~1.2]{A26}. Here $D_1\subset\C^2$ is a bidisc minus a bent slit and $\Delta$ is the open unit disc.}\label{tab:classes}
\end{table}

Property~\OT\ has consequences beyond the extension theorem, because holomorphic functions and weights on $D$ extend to the pseudoconvex domain $G$.
For example, Berndtsson proved that the Bergman kernels of the sections of a pseudoconvex domain vary plurisubharmonically \cite{Be06}, and the same holds on every domain with property~\OT\ (\cref{cor:fibre-kernels}).
For weights that are bounded above, property~\OTb\ suffices.
Without property~\OTb, the statement can fail for the weight $0$.
On a bidisc minus a straight slit, the Bergman kernel is that of the bidisc, but the kernel of one section is too large, and the variation is not plurisubharmonic (\cref{rem:slit-kernels}).

To our knowledge, the bounded domains with property~\OT\ have not been described before.
Beyond pseudoconvex domains, the property was known for complete K\"ahler domains \cite{A26}.
The known converses for the domain, such as the theorem of Liu and Zhang above, assume an estimate with an optimal constant, and either the condition $\interior\overline D=D$ or a weight formed with the distance to the boundary \cite[Corollary~1.3]{LZ24b}.
\Cref{thm:converse} assumes no estimate, no condition on the boundary and no particular weight, and it describes the set $E$ that this condition excludes.
We have also not found the compact set and the function of \cref{thm:separation} in the literature.

\subsection{Method of proof}\label{subsec:method}

We outline the proof of \cref{thm:converse}, which contains that of \cref{thm:bounded-weights}, and then the construction for \cref{thm:separation}.

In \cref{thm:converse}, \ref{it:conv-ot} contains \ref{it:conv-lines}.
The implication from \ref{it:conv-form} to \ref{it:conv-ot} uses known arguments: functions and weights are extended from $D$ to $G$ as across removable singularities, and the Ohsawa--Takegoshi theorem is applied on $G$ (\cref{prop:sections,lem:transfer}).
The new part is the implication from \ref{it:conv-lines} to \ref{it:conv-form}.
It has two steps, in which no pseudoconvex domain $G$ is given in advance and the set $E$ need not be pluripolar.

\emph{Step 1: the envelope of holomorphy is a domain.}
The envelope of holomorphy of $D$ is at first a Riemann domain $X$ over $\C^n$, which may have several sheets over one point, and $D$ is an open subset of $X$.
Let $L$ be a complex line, and let $V$ be a component of the part of $X$ over $L$ that meets $D$.
No point of the boundary of $V\cap D$ in $V$ lies over a point of $D$.
We show that it is polar.
It then does not separate $V$, so it is all of $V\setminus D$.
Suppose that the boundary contains a compact set $K$ that is not polar, in a part of $V$ that projects injectively to $L$.
Then $K$ carries a measure whose Cauchy transform $c$ is an $L^2$ holomorphic function on $D\cap L$ and agrees with no entire function outside $K$.
By \ref{it:conv-lines}, $c$ and its divided differences $(c(\zeta)-c(a))/(\zeta-a)$, $a\notin K$, extend to $D$, hence to $X$.
The divided differences force the extension of $c$ to be equal to $c$ over every point outside $K$.
So $c$ would extend across $K$ to an entire function, a contradiction.
Integration over lines then shows that $X\setminus D$ has measure zero.
Hence two sheets of $X$ cannot lie over the same point, and $X$ is a domain $\widehat D$ of $\C^n$ (\cref{thm:schlicht}).
This gives \ref{it:form-G} and \ref{it:form-E} for $G=\widehat D$ and $E=\widehat D\setminus D$.
The step uses only the weight $\varphi=0$, and it also proves that \ref{it:bw-lines} implies \ref{it:bw-form} in \cref{thm:bounded-weights}.

\emph{Step 2: every weight is bounded above near $E$.}
Let $\varphi$ be a plurisubharmonic function on $D$, and let $p\in D$ be a point close to $E$ with $\varphi(p)>-\infty$.
There are a complex line $L$ and a closed disc $\Delta\subset L\cap\widehat D$ with $p\in\Delta$ and $\partial\Delta\subset D$ (\cref{lem:cylinder}).
The estimate comes from dimension one.
Since $D\cap L$ is an open subset of the plane, the Ohsawa--Takegoshi theorem for the point $p$ gives a holomorphic function $f$ on $D\cap L$ with $f(p)=1$ and $\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L\le Ce^{-\varphi(p)}$.
By \ref{it:conv-lines}, $f$ extends to a holomorphic function $F$ on $D$, and $F$ extends to $\widehat D$.
No estimate for $F$ is needed.
By the maximum principle on $\Delta$, there is a point $b\in\partial\Delta$ with $\lvert f(b)\rvert=\lvert F(b)\rvert\ge1$.
Let $r>0$ be so small that the points of $L$ at distance at most $r$ from $\partial\Delta$ lie in $D$, and let $M$ be the supremum of $\varphi$ over these points.
The mean value inequality for $\lvert f\rvert^2$ on the disc of radius $r$ about $b$ gives
\[
\pi r^2e^{-M}\le\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L\le Ce^{-\varphi(p)},
\]
so $\varphi(p)\le M+\log(C/\pi r^2)$.
The numbers $r$ and $M$ can be chosen uniformly for $p$ near a given point of $E$ (\cref{thm:one-weight}).
A plurisubharmonic function that is bounded above near $E$ extends across $E$, because on almost every complex line it extends across a polar set (\cref{lem:bounded-psh}).
This gives \ref{it:form-psh}.

\emph{The construction for \cref{thm:separation}.}
\Cref{thm:separation} requires a ball $G$ and a compact set $E$ with \ref{it:form-E} and without \ref{it:form-psh}.
If $E$ is compact and pluripolar, then \ref{it:form-psh} holds.
The set $E$ must therefore meet every complex line in a polar set without being pluripolar, and it must carry a plurisubharmonic function that is unbounded above.
The building block is a smooth nonnegative function that is at least $1$ on a small ball, vanishes outside a larger ball, and is plurisubharmonic except near a compact subset $X$ of a sphere that meets every complex line in a bounded number of points (\cref{fig:one-scale}).
Near $X$, we replace it by a large multiple of a sum of small copies of the building block centred at points of $X$.
This moves the failure of plurisubharmonicity to the small copies of $X$ (\cref{fig:iteration}).
Repeating this with multiples that tend to infinity gives compact sets $X_j$ that converge to $E$, and a limit function that is smooth and plurisubharmonic outside $E$ and unbounded above near every point of $E$.
At each step, every line section of $E$ lies in a number of discs that is bounded independently of the line, and the copies are chosen so small that the radii are very small compared with this number. Hence the line sections of $E$ are polar.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{The complete K\"ahler case.}
In \cite{A26} we proved that a bounded complete K\"ahler domain $D$ has property~\OT, and that $D=G\setminus E$ for a pseudoconvex domain $G$ and a closed pluripolar set $E$ across which all plurisubharmonic functions extend.
The proofs there use the completeness of the metric.
Here no metric is assumed, the conditions are necessary and sufficient, and $E$ need not be pluripolar.
The proofs of \cref{thm:converse,thm:bounded-weights,thm:separation} do not use these two theorems.

\emph{Converses to $L^2$ theorems.}
Converse statements are known for the weight, the metric and the analytic set in $L^2$ theorems of this kind.
Deng, Ning and Wang proved that, on a fixed domain, an upper semicontinuous weight is plurisubharmonic if extension from the centre of every holomorphic cylinder in the domain to the cylinder holds with the optimal estimate \cite{DNW21}.
Hosono and Inayama proved, under regularity assumptions, that a weight is plurisubharmonic if a twisted form of H\"ormander's $L^2$ estimate holds for it, and they defined positivity notions for singular metrics on vector bundles by such conditions \cite{HI21}.
Guan and Li proved that a germ of an analytic set is regular if and only if the extension theorem holds for it on small balls \cite[Theorem~1.2]{GL18}.
For the domain itself, Liu and Zhang start from estimates for the Cauchy--Riemann equation and conclude that the domain is pseudoconvex \cite{LZ24a,LZ24b}.

\emph{Sets that are polar on complex lines.}
The condition of \cref{def:polar-on-lines}, that each component of a section lies in $E$ or meets it in a polar set, appears in the work of Pflug and Zwonek on $L^2_h$-domains of holomorphy \cite{PZ00}.
For a bounded pseudoconvex domain whose Bergman kernel is bounded near a boundary point, they deduce from the Ohsawa--Takegoshi theorem that near this point the complement meets every complex line in a polar set or contains the whole section \cite[proof of Theorem~1]{PZ00}.
The Cauchy integral on parallel discs in \cref{prop:sections} is their method \cite[Lemma~9]{PZ00}.
For $D=G\setminus E$ as in \cref{thm:bounded-weights}, the set $G\setminus\widehat D$ is pluripolar by \cite[Lemma~11]{PZ00} (\cref{rem:pluripolar-part}).
Ebenfelt, Treuer and Xiao state the same consequence of this lemma for closed sets with pseudoconvex complement across which $L^2$ holomorphic functions extend \cite[Section~1]{ETX25}.

\emph{Bounds for a weight.}
The use of an extension from a point to bound a weight from above goes back to Chen, Wu and Wang \cite[Proposition~6.1]{CWW14}, who treat generalized annuli.
In Step~2 of \cref{subsec:method}, the extension has no estimate, and the bound comes from the function on the line.

\emph{Extension of plurisubharmonic functions.}
Plurisubharmonic functions extend across closed sets of $(2n-2)$-dimensional Hausdorff measure zero by a theorem of Shiffman \cite{Sh72}, and across compact pluripolar sets by a theorem of Cegrell \cite[Theorem~6.5]{Ce78}.
Chen and Yang proved that, across a relatively closed pluripolar subset of a bounded pseudoconvex domain, they extend to the envelope of holomorphy of the complement \cite[Theorem~3.8]{CY26}.
For a smooth torus that is not pluripolar, extension follows from a theorem of Karpova \cite{Ka91} (\cref{ex:torus}).
Cegrell also gave a compact set across which a locally bounded-above plurisubharmonic function does not extend \cite[Section~4, Example~2]{Ce78}.
In \cref{thm:separation}, every plurisubharmonic function locally bounded above near the compact set extends across it by \cref{lem:bounded-psh}.
The function that does not extend is smooth and unbounded above near each point of the set.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:preliminaries} collects the conventions and the facts on polar sets and envelopes of holomorphy.
\Cref{sec:lines} treats extension from complex lines without weights and proves \cref{thm:bounded-weights}.
\Cref{sec:weights} proves \cref{thm:converse} one weight at a time and applies it to the Bergman kernels of sections (\cref{cor:fibre-kernels}).
On a domain with property~\OTb, condition \ref{it:conv-lines} for a weight $\varphi$ is equivalent to the estimate \eqref{eq:ot} for $\varphi$ and to the extension of $\varphi$ to the envelope of holomorphy (\cref{thm:one-weight}).
\Cref{sec:removed-set} gives the sharp dimension bound for the removed set.
\Cref{sec:test-weight} constructs, on every bounded domain, a single weight for which condition \ref{it:conv-lines} is equivalent to property~\OT\ (\cref{thm:test-weight}).
\Cref{sec:separation} proves \cref{thm:separation}, compares the compact set in its proof with a smooth torus and states an open question.
\Cref{sec:examples} collects the properties of the class of domains with property~\OT\ in \cref{prop:class} and gives the examples for them.
\Cref{thm:converse,thm:bounded-weights,thm:separation} are formalized in Lean~4 with Mathlib (\cref{sec:formalization}).

\subsection{Notation}\label{subsec:notation}

We allow subharmonic and plurisubharmonic functions to be identically $-\infty$ on connected components, unless stated otherwise.
A bar denotes the closure of a set, and $\widehat D$ is the envelope of holomorphy of $D$ once it is known to be a domain in $\C^n$.
Throughout, $D$ is a bounded domain in $\C^n$, $G$ is a bounded pseudoconvex domain that contains $D$, $E$ is the set $G\setminus D$, $H$ is a complex affine subspace, and $L$ is a complex line.

\subsection{AI disclosure}\label{subsec:ai}

The proofs of the main results were found with GPT-6.3 Astra and Claude Fable~5.2.
The text, the Lean formalization, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{Preliminaries}\label{sec:preliminaries}

We fix the conventions on weights and polar sets, and we state the known results that the proofs use.

\subsection{Weights and conventions}\label{subsec:weights}

We first fix how we treat weights that are $-\infty$ on parts of a section, and what polar means.

\emph{Weights.}
As in \cite[Section~2.1]{A26}, we allow a plurisubharmonic function to be identically $-\infty$ on connected components.
In particular, the restriction of a plurisubharmonic weight $\varphi$ to $D\cap H$ is plurisubharmonic.
If $\varphi=-\infty$ on a component of $D\cap H$ and $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$, then $f=0$ on this component, and the integrand is $0$ there by the convention of \cref{subsec:results}.
For $\varphi\equiv-\infty$ on $D$, the only data of finite weighted norm are zero, and we may take $F=0$.
We identify a complex affine subspace of dimension $m\ge1$ with $\C^m$ by a complex affine isometry.
On a complex line $L$, the measure $dV_L$ is then the area measure of $\C$.

\emph{Polar sets.}
A subset $A$ of $\C$ is \emph{polar} if every point of $A$ has a connected open neighbourhood $U$ and a subharmonic function $u\not\equiv-\infty$ on $U$ with $A\cap U\subset\{u=-\infty\}$.
A countable union of polar sets is polar \cite[Section~2.1]{A26}.
Biholomorphic maps between open subsets of $\C$ preserve polarity.
We call a closed subset $A$ of a Riemann surface polar if, for every coordinate disc $z\colon N\to\C$, the set $z(A\cap N)$ is polar.

\subsection{The Ohsawa--Takegoshi theorem}\label{subsec:ot}

We use the following form of the theorem, in which the constant does not depend on the dimension of the ambient space.

\begin{lemma}[Ohsawa--Takegoshi {\cite[Theorems~3.4 and~4.2]{Oh20}}]\label{fact:ot}
For every integer $k\ge1$ and every $\delta>0$, there is a constant $C(k,\delta)$, nondecreasing in $\delta$, with the following property.
Let $\Omega\subset\C^m$, $m\ge k$, be a bounded pseudoconvex domain of diameter at most $\delta$, let $H\subset\C^m$ be a complex affine subspace of codimension $k$, and let $\varphi$ be a plurisubharmonic function on $\Omega$.
For every holomorphic function $f$ on $\Omega\cap H$ with $\int_{\Omega\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ there is a holomorphic function $F$ on $\Omega$ with $F=f$ on $\Omega\cap H$ and
\[
\int_\Omega\lvert F\rvert^2e^{-\varphi}\,dV\le C(k,\delta)\int_{\Omega\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H .
\]
\end{lemma}

\begin{proof}[Proof of \cref{fact:ot}]
In \cite{Oh20}, the constant depends on $k$ and on the diameter of $\Omega$.
A dilation by $t>0$ multiplies the constant for codimension $k$ by $t^{2k}$.
Hence a constant for one diameter is also a constant for all smaller diameters, and $C(k,\delta)$ can be chosen nondecreasing in $\delta$.
We fix such a choice.

The weight $\varphi$ may be identically $-\infty$ on a component of $\Omega\cap H$.
This case, and that of a general $\varphi$, follow with the same constant from the case of weights that are bounded below \cite[Remark~2.4]{A26}.
\end{proof}

\subsection{Polar sets in the plane}\label{subsec:polar}

Closed polar sets are negligible for the functions that we consider, and compact sets that are not polar carry probability measures whose logarithmic potentials are bounded below.

\begin{lemma}\label{fact:removable}
Let $U\subset\C$ be an open set and $A\subset U$ a relatively closed polar set.
\begin{enumerate}
\item\label{it:polar-null} The set $A$ has area zero, and if $U$ is connected, then $U\setminus A$ is connected.
\item\label{it:polar-circles} For every $a\in U$ and every $\rho>0$, there is a number $r\in(0,\rho)$ such that $\{\lvert\zeta-a\rvert\le r\}\subset U$ and the circle $\{\lvert\zeta-a\rvert=r\}$ does not meet $A$.
\item\label{it:polar-holomorphic} Let $f$ be a holomorphic function on $U\setminus A$ such that every point of $A$ has a neighbourhood $U'\subset U$ with $\int_{U'\setminus A}\lvert f\rvert^2\,dV<\infty$. Then $f$ extends to a holomorphic function on $U$. In particular, this holds if $f$ is bounded near every point of $A$.
\item\label{it:polar-subharmonic} A subharmonic function on $U\setminus A$ that is bounded above near every point of $A$ extends to a unique subharmonic function on $U$.
\end{enumerate}
\end{lemma}

The assertion on the area in \ref{it:polar-null} and part \ref{it:polar-subharmonic} are in \cite[Chapter~I, Section~5.F and Theorem~5.23]{Dem}.
The other assertions are stated in \cite[p.~3]{PZ00}, and part \ref{it:polar-holomorphic} goes back to Carleson (see \cite[Theorem~13.3]{Bj06}).

\begin{lemma}\label{fact:energy}
Let $K\subset\C$ be a compact set.
The set $K$ is not polar if and only if there is a nonzero finite positive Borel measure $\nu$ on $K$ with $\iint\log\lvert\zeta-t\rvert\,d\nu(\zeta)\,d\nu(t)>-\infty$.
\end{lemma}

In \cite{Ra95} a set is called polar if it carries no nonzero finite Borel measure with compact support and finite energy \cite[Definition~3.2.2]{Ra95}.
For compact sets this agrees with our definition by \cite[Theorems~3.5.1 and 3.5.2 and Corollary~3.2.5]{Ra95}, which gives the lemma.

\subsection{Envelopes of holomorphy}\label{subsec:envelope}

The envelope of holomorphy of $D$ is in general not a domain of $\C^n$ but a manifold over $\C^n$.

\begin{lemma}\label{fact:envelope}
Let $D\subset\C^n$ be a bounded domain.
There are a connected Stein manifold $X$ of dimension $n$, a locally biholomorphic map $p\colon X\to\C^n$ and a holomorphic map $\iota\colon D\to X$ with $p\circ\iota=\mathrm{id}_D$ and the following properties.
\begin{enumerate}
\item\label{it:env-extension} For every holomorphic function $f$ on $D$ there is a unique holomorphic function $\widehat f$ on $X$ with $\widehat f\circ\iota=f$.
\item\label{it:env-bounded} The map $\iota$ is biholomorphic onto the open set $\iota(D)$, and $p(X)$ is bounded.
\item\label{it:env-maximal} Let $G'\supset D$ be a domain in $\C^n$ to which all holomorphic functions on $D$ extend holomorphically. Then there is a holomorphic map $\sigma\colon G'\to X$ with $p\circ\sigma=\mathrm{id}_{G'}$ and $\sigma=\iota$ on $D$.
\item\label{it:env-inclusion} Suppose that $p$ is injective, and let $G\supset D$ be a pseudoconvex domain in $\C^n$. Then $p(X)\subset G$.
\end{enumerate}
\end{lemma}

\begin{proof}
The triple $(X,p,\iota)$ is the envelope of holomorphy of $D$ as a Riemann domain over $\C^n$.
It exists by Thullen's theorem and is Stein by the Cartan--Thullen theorem \cite[Theorems~1.8.4 and~1.10.4]{JP00}.

\ref{it:env-extension} and \ref{it:env-maximal}
These are part of the definition of the envelope of holomorphy (see also \cite[Section~2]{JP13}).

\ref{it:env-bounded} and \ref{it:env-inclusion}
The map $\iota$ is injective because $p\circ\iota=\mathrm{id}_D$, and it is locally biholomorphic because $p$ is.
By \ref{it:env-extension} and \cite[Lemma~6.4]{A26}, every pseudoconvex domain of $\C^n$ that contains $D$ contains $p(X)$.
This gives \ref{it:env-inclusion}, and for a ball that contains $D$, it shows that $p(X)$ is bounded.
\end{proof}

If $p$ is injective, we identify $X$ with the domain $\widehat D=p(X)$ of $\C^n$ and $\iota$ with the inclusion.
We then say that the envelope of holomorphy of $D$ is a domain of $\C^n$.
In this case, $\widehat D$ is a bounded pseudoconvex domain that contains $D$.
\section{Extension from complex lines and bounded weights}\label{sec:lines}

Condition \ref{it:conv-lines} of \cref{thm:converse} for the single weight $\varphi=0$ forces $D$ to be the complement, in a bounded pseudoconvex domain, of a set that is polar on complex lines (\cref{thm:schlicht}).
Conversely, holomorphic $L^2$ functions extend across such a set on sections of every dimension (\cref{prop:sections}), and so do plurisubharmonic functions that are bounded above (\cref{lem:bounded-psh}).
Together, these facts characterize property~\OTb\ (\cref{thm:bounded-weights}).

\subsection{Polar sets in one variable}\label{subsec:one-variable}

We use the Cauchy transform together with its divided differences to test whether holomorphic functions can be continued to a Riemann surface.

\begin{lemma}\label{lem:cauchy-transform}
Let $K\subset\C$ be a compact set that is not polar.
There is a locally $L^2$ function $c_K$ on $\C$, holomorphic on $\C\setminus K$, such that no entire function agrees with $c_K$ on $\C\setminus K$.
\end{lemma}

\begin{proof}
Take a probability measure $\mu$ on $K$ of finite logarithmic energy by \cref{fact:energy}.
Put
\[
c_K(\zeta)=\int\frac{d\mu(t)}{t-\zeta}
\]
where the integral converges absolutely, and put $c_K=0$ elsewhere.
It is holomorphic on $\C\setminus K$, and $\zeta c_K(\zeta)\to-1$ as $\zeta\to\infty$.
An entire function agreeing with it there would tend to zero at infinity and hence vanish, which is impossible.

Let $B$ be a disc containing $K$, of diameter $R$.
For distinct $s,t\in K$, put $d=\lvert s-t\rvert$.
Where $r=\lvert\zeta-s\rvert\le\lvert\zeta-t\rvert$, we have $r+d\le3\lvert\zeta-t\rvert$.
Integrating in polar coordinates about $s$ on this part of $B$ and about $t$ on the other part gives
\[
\int_B\frac{dV(\zeta)}{\lvert\zeta-s\rvert\lvert\zeta-t\rvert}
\le 12\pi\int_0^R\frac{dr}{r+d}
=12\pi\log(1+R/d).
\]
Finite energy implies that the diagonal has $(\mu\times\mu)$-measure zero and that the last bound is integrable with respect to $\mu\times\mu$.
Thus, by Tonelli's theorem, $\int_B(\int\lvert t-\zeta\rvert^{-1}\,d\mu(t))^2\,dV(\zeta)<\infty$.
\end{proof}

\begin{lemma}\label{lem:divided-differences}
Let $\Omega\subset\C$ be a bounded open set, $V$ a connected Riemann surface and $p\colon V\to\C$ locally biholomorphic.
Let $U\subset V$ be a nonempty open set with $p(U)\subset\Omega$.
Suppose that for every holomorphic $L^2$ function $f$ on $\Omega$ there is a holomorphic function on $V$ agreeing with $f\circ p$ on $U$.
If $N\subset V$ is open and $p|_N$ is injective, then every compact subset of $p(N)\setminus\Omega$ is polar.
\end{lemma}

\begin{proof}
Suppose that $K\subset p(N)\setminus\Omega$ is compact and not polar, and take $c=c_K$ from \cref{lem:cauchy-transform}.
For $a\in\C\setminus K$ put
\[
h_a(\zeta)=\frac{c(\zeta)-c(a)}{\zeta-a},
\qquad h_a(a)=c'(a).
\]
Both $c$ and $h_a$ are holomorphic and $L^2$ on $\Omega$.
Indeed, $\Omega$ is bounded, $h_a$ is bounded near $a$, and away from $a$ we use that $c$ is locally $L^2$ on $\C$.
Let $g$ and $g_a$ be the corresponding holomorphic functions on $V$.
The identity $g=(p-a)g_a+c(a)$ holds on $U$, hence on all of $V$.
At each $x\in V$ with $p(x)\notin K$, taking $a=p(x)$ gives $g(x)=c(p(x))$.
Thus $g\circ(p|_N)^{-1}$ on $p(N)$ and $c$ on $\C\setminus K$ define an entire function, a contradiction.
\end{proof}

\begin{lemma}\label{lem:polar-boundary}
Let $U$ be a nonempty open subset of a connected Riemann surface $V$.
If its boundary in $V$ is polar, then $V\setminus U=\partial U$.
\end{lemma}

\begin{proof}
For every $s\in\partial U$ take a coordinate disc $N$ about $s$.
By \cref{fact:removable}~\ref{it:polar-null}, $N\setminus\partial U$ is connected.
It meets $U$ and is the disjoint union of the open sets $N\cap U$ and $N\setminus\overline U$.
Thus $N\subset\overline U$, so $\overline U$ is both open and closed in $V$ and equals $V$.
\end{proof}

\subsection{The envelope of holomorphy}\label{subsec:lines-envelope}

We show that extension from complex lines makes the envelope of holomorphy of $D$ a domain of $\C^n$.

\begin{theorem}\label{thm:schlicht}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain.
Suppose that for every complex line $L$ that meets $D$, every holomorphic function $f$ on $D\cap L$ with $\int_{D\cap L}\lvert f\rvert^2\,dV_L<\infty$ is the restriction of a holomorphic function on $D$.
Then the following hold.
\begin{enumerate}
\item\label{it:sch-envelope} The envelope of holomorphy of $D$ is a bounded pseudoconvex domain $\widehat D$ of $\C^n$, and $D\subset\widehat D\subset\overline D$.
\item\label{it:sch-null} The set $\widehat D\setminus D$ is relatively closed in $\widehat D$ and has Lebesgue measure zero.
\item\label{it:sch-lines} For every complex line $L$ and every connected component $V$ of $\widehat D\cap L$ that meets $D$, the set $V\setminus D$ is polar. In particular, $\widehat D\setminus D$ is polar on complex lines in $\widehat D$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $X$, $p$ and $\iota$ be as in \cref{fact:envelope}, and write $\widehat f$ for the extension to $X$ of a holomorphic function $f$ on $D$.
We first prove the analogue of \ref{it:sch-lines} on $X$.
This analogue and integration over lines show that $X\setminus\iota(D)$ has measure zero.
It follows that two sheets of $X$ cannot lie over the same point.

\emph{Step 1: the sections of $X$.}
Let $L$ be a complex line.
The set $p^{-1}(L)$ is a closed complex submanifold of $X$ of dimension one, and $p$ maps it locally biholomorphically to $L$.
Let $V$ be a connected component of $p^{-1}(L)$ that meets $\iota(D)$, and put $U=V\cap\iota(D)$, a nonempty open subset of $V$.
We claim that $V\setminus\iota(D)$ is polar in $V$.
Since $p\circ\iota=\mathrm{id}_D$, we have $p(x)\in D\cap L$ and $x=\iota(p(x))$ for all $x\in U$.
Let $\partial U$ be the boundary of $U$ in $V$.

We show first that $p(\partial U)$ does not meet $D$.
Let $s\in\partial U$ and suppose that $p(s)\in D$.
Choose points $x_j\in U$ with $x_j\to s$.
Then $x_j=\iota(p(x_j))\to\iota(p(s))$, so $s=\iota(p(s))\in V\cap\iota(D)=U$.
This is impossible, because $U$ is open in $V$.

Identify $L$ with $\C$ and put $\Omega=D\cap L$.
For each holomorphic $L^2$ function $f$ on $\Omega$, take an extension $F$ to $D$ by hypothesis.
Then $\widehat F|_V$ agrees with $f\circ p$ on $U$.
For every coordinate disc $N$ of $V$ on which $p$ is injective, the set $p(N\cap\partial U)$ is relatively closed in $p(N)$ and disjoint from $\Omega$.
It is a countable union of compact sets, each polar by \cref{lem:divided-differences}.
Thus $\partial U$ is polar in $V$, since every coordinate disc is covered by countably many such discs and changes of coordinate preserve polarity.
By \cref{lem:polar-boundary}, $V\setminus\iota(D)=V\setminus U=\partial U$ is polar in $V$.

\emph{Step 2: the set $S=X\setminus\iota(D)$ has measure zero for the volume form $p^*dV$.}
The set $S$ is closed.
Let $s$ be a point of the closure of $\iota(D)$ in $X$, let $N$ be an open neighbourhood of $s$ that $p$ maps biholomorphically onto a ball $B$, and choose $x\in N\cap\iota(D)$.
For every complex line $L$ through $p(x)$, the set $B\cap L$ is a disc.
Hence $N\cap p^{-1}(L)$ is connected and contains $x$, so it lies in a component of $p^{-1}(L)$ that meets $\iota(D)$.
By Step 1, the set $S\cap N\cap p^{-1}(L)$ has area zero.
In polar coordinates with centre $p(x)$, Lebesgue measure on $B$ is, up to a constant factor, the integral over the lines $L$ through $p(x)$ of the measures $\lvert w-p(x)\rvert^{2n-2}\,dV_L(w)$.
Hence $S\cap N$ has measure zero by Fubini's theorem.

A closed set of measure zero has no interior point, so $N$ lies in the closure of $\iota(D)$.
Hence this closure is open.
It is also closed and not empty.
Since $X$ is connected, it is $X$.
Thus every point of $X$ has a neighbourhood $N$ as above.
Countably many of them cover $X$, and $S$ has measure zero.

\emph{Step 3: the map $p$ is injective.}
Suppose that $x\ne y$ are points of $X$ with $p(x)=p(y)$.
Choose disjoint open neighbourhoods $N_1$ of $x$ and $N_2$ of $y$ that $p$ maps biholomorphically onto one ball $B$.
By Step 2, the sets $p(N_1\cap\iota(D))$ and $p(N_2\cap\iota(D))$ have full measure in $B$, so they have a common point $z$.
Then $z\in D$, and the points of $N_1\cap\iota(D)$ and of $N_2\cap\iota(D)$ over $z$ are both equal to $\iota(z)$.
This contradicts $N_1\cap N_2=\varnothing$.

\emph{Conclusion.}
By Step 3 and \cref{fact:envelope}, the envelope of holomorphy of $D$ is the bounded pseudoconvex domain $\widehat D=p(X)$.
Moreover, $\iota$ becomes the inclusion $D\subset\widehat D$.
The set $\widehat D\setminus D$ corresponds to $S$, so \ref{it:sch-null} is Step 2.
In particular, $D$ is dense in $\widehat D$, which gives $\widehat D\subset\overline D$ and completes the proof of \ref{it:sch-envelope}.
Step 1 gives the claim of \ref{it:sch-lines} for the components that meet $D$.
A component $V$ of $\widehat D\cap L$ that does not meet $D$ is contained in $\widehat D\setminus D$, so $\widehat D\setminus D$ is polar on complex lines in $\widehat D$.
\end{proof}

\subsection{Cylinders of discs}\label{subsec:cylinders}

Let $E$ be polar on complex lines in a bounded pseudoconvex domain $G$.
Around every point of $E$, we construct a family of parallel closed discs whose boundary circles avoid $E$ and which meet $E$ in polar sets.
Values and estimates on the circles then control functions on the discs (\cref{fig:cylinder}).

\begin{lemma}\label{lem:cylinder}
Let $D=G\setminus E$, where $G\subset\C^n$ is a bounded pseudoconvex domain and $E\ne G$ is a relatively closed subset of $G$ that is polar on complex lines in $G$.
\begin{enumerate}
\item\label{it:cyl-interior} The set $E$ has no interior point, so $D$ is dense in $G$.
\item\label{it:cyl-discs} Let $H\subset\C^n$ be a complex affine subspace of dimension $m$, $1\le m\le n$, let $V$ be a connected component of $G\cap H$, and let $s\in V$ be a point of the closure of $V\cap D$. Then there are a unit vector $e$ in the direction of $H$ and numbers $r,\varepsilon>0$ with the following properties. Let $Y$ be the orthogonal complement of $e$ in the direction of $H$, and put
\[
\Delta_y=\{s+y+\zeta e:\ \zeta\in\C,\ \lvert\zeta\rvert\le r\},\qquad y\in Y .
\]
For all $y\in Y$ with $\lvert y\rvert\le\varepsilon$, the disc $\Delta_y$ lies in $V$, and $\Delta_y\setminus D$ is a compact polar subset of the open disc. The union of the circles $\partial\Delta_y$, $\lvert y\rvert\le\varepsilon$, is a compact subset of $D$.
\end{enumerate}
\end{lemma}

In the situation of \ref{it:cyl-discs}, we write
\[
N_s=\{s+y+\zeta e:\ y\in Y,\ \lvert y\rvert<\varepsilon,\ \lvert\zeta\rvert<r\}.
\]
We call this neighbourhood of $s$ in $V$ the \emph{cylinder around $s$}.
On $N_s$, we use the coordinates $(y,\zeta)$ and write $f(y,\zeta)$ for $f(s+y+\zeta e)$.
For $H=\C^n$ and $V=G$, part \ref{it:cyl-interior} shows that \ref{it:cyl-discs} applies to every $s\in E$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \fill[black!10] (-3,1.4) -- (3,1.4) arc[start angle=90,end angle=-90,x radius=0.42,y radius=1.4]
    -- (-3,-1.4) arc[start angle=270,end angle=90,x radius=0.42,y radius=1.4] -- cycle;
  \draw[very thin] (-3,1.4) -- (3,1.4) (-3,-1.4) -- (3,-1.4);
  \foreach \x in {-3,-1.5,0,1.5,3}
    \draw[fill=white,line width=1.1pt] (\x,0) ellipse [x radius=0.42,y radius=1.4];
  \fill (-3.08,0.55) circle (1.3pt) (-2.9,-0.3) circle (1.3pt) (-3.02,-0.62) circle (1.3pt);
  \fill (-1.55,0.35) circle (1.3pt) (-1.38,-0.15) circle (1.3pt) (-1.6,-0.7) circle (1.3pt);
  \fill (0.1,0.62) circle (1.3pt) (-0.12,-0.6) circle (1.3pt);
  \fill (1.42,0.5) circle (1.3pt) (1.6,-0.35) circle (1.3pt);
  \fill (3.05,0.25) circle (1.3pt) (2.9,-0.5) circle (1.3pt) (3.1,0.7) circle (1.3pt);
  \fill (0,0) circle (2.2pt);
  \draw[very thin] (0.06,-0.06) -- (0.75,-0.75);
  \node[fill=black!10,inner sep=1.5pt] at (0.8,-0.82) {$s$};
  \node[above] at (0,1.4) {$\Delta_0$};
  \node[above] at (1.5,1.4) {$\Delta_y$};
  \node[above] at (-2.25,1.4) {$N_s$};
  \draw[very thin] (3.3,-0.9) -- (4.1,-1.15);
  \node[right] at (4.1,-1.15) {$\partial\Delta_y\subset D$};
  \draw[very thin] (3.12,0.7) -- (4.1,0.95);
  \node[right] at (4.1,0.95) {$\Delta_y\cap E$};
  \draw[->] (-4.4,-1.9) -- (-3.4,-1.9) node[right] {$y$};
  \draw[->] (-4.4,-1.9) -- (-4.4,-0.9) node[above] {$\zeta$};
\end{tikzpicture}
\caption{The discs of \cref{lem:cylinder} around a point $s\in E$ (schematic).
The dots stand for the polar sets $\Delta_y\cap E$.}
\label{fig:cylinder}
\end{figure}

\begin{proof}[Proof of \cref{lem:cylinder}]
\ref{it:cyl-interior}
Let $Z$ be the interior of $E$, and let $q\in G$ be a point of the closure of $Z$.
Let $B\subset G$ be an open ball around $q$, and choose $x\in B\cap Z$.
For $z\in B$ with $z\ne x$, let $L$ be the complex line through $x$ and $z$.
The disc $B\cap L$ lies in a component $V$ of $G\cap L$, and $V\cap E$ contains a neighbourhood of $x$ in $L$, so it is not polar.
Hence $V\subset E$ and $z\in E$.
This shows that $B\subset E$, so $q\in Z$.
Thus $Z$ is open and closed in the connected set $G$.
Since $Z$ does not meet $D$, and $D\ne\varnothing$, the set $Z$ is not $G$.
Hence $Z$ is empty.

\ref{it:cyl-discs}
Let $B$ be an open ball of $H$ around $s$ with $\overline B\subset V$.
Choose $x\in B\cap D$ with $x\ne s$, let $e$ be the unit vector in the direction of $x-s$, and put $L=s+\C e$.
The disc $B\cap L$ is connected, lies in $G\cap L$ and contains $x\in D$.
Hence it lies in a component $V_0$ of $G\cap L$ that is not contained in $E$, and $V_0\cap E$ is a relatively closed polar subset of $V_0$.
By \cref{fact:removable}~\ref{it:polar-circles}, applied to the disc $B\cap L$, there is $r>0$ such that $\Delta_0=\{s+\zeta e:\lvert\zeta\rvert\le r\}$ lies in $B$ and its boundary circle does not meet $E$ (\cref{fig:cylinder}).
Since $E$ is relatively closed in $G$, compactness gives $\varepsilon>0$ such that, for $\lvert y\rvert\le\varepsilon$, the discs $\Delta_y$ lie in $B$ and their boundary circles do not meet $E$.
The union of these circles is compact, and it lies in $D$.

Let $\lvert y\rvert\le\varepsilon$.
The disc $\Delta_y$ is connected, lies in $G\cap(s+y+\C e)$ and meets $D$ on its boundary circle.
Hence it lies in a component of this section that is not contained in $E$.
So $\Delta_y\cap E=\Delta_y\setminus D$ is polar, closed and disjoint from the circle $\partial\Delta_y$.
\end{proof}

The argument for \cref{prop:sections}~\ref{it:sec-extension} is that of Pflug and Zwonek \cite[Lemma~9]{PZ00}.

\begin{proposition}\label{prop:sections}
Let $D=G\setminus E$ be as in \cref{lem:cylinder}.
Let $H\subset\C^n$ be a complex affine subspace of dimension $m$, $1\le m\le n$, and let $V$ be a connected component of $G\cap H$ that meets $D$.
\begin{enumerate}
\item\label{it:sec-dense} The set $V\cap D$ is dense in $V$, and $V\setminus D$ has measure zero for $dV_H$. In particular, $E$ has Lebesgue measure zero.
\item\label{it:sec-extension} Let $f$ be a holomorphic function on $V\cap D$ with $\int_{K\cap D}\lvert f\rvert^2\,dV_H<\infty$ for every compact set $K\subset V$. Then $f$ is the restriction of a holomorphic function on $V$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:sec-dense}
Let $s\in V$ be a point of the closure of $V\cap D$ in $V$, and take the discs $\Delta_y$ and the cylinder $N_s$ of \cref{lem:cylinder}.
Every set $\Delta_y\setminus D$ has area zero, so $N_s\setminus D$ has measure zero for $dV_H$ by Fubini's theorem.
In particular, $V\cap D$ is dense in $N_s$.
Hence the closure of $V\cap D$ in $V$ is open in $V$.
It is also closed and not empty.
Since $V$ is connected, it is $V$.
Thus every point $s\in V$ has a neighbourhood $N_s$ as above, and countably many of them cover $V$.
The assertion on $E$ is the case $H=\C^n$, $V=G$.

\ref{it:sec-extension}
For $m=1$, the set $V\setminus D=V\cap E$ is relatively closed and polar in $V$, and the assertion is \cref{fact:removable}~\ref{it:polar-holomorphic}.
Let $m\ge2$ and $s\in V\setminus D$.
By \ref{it:sec-dense}, \cref{lem:cylinder} applies to $s$.
By Fubini's theorem, for almost every $y$ the function $f(y,\cdot)$ is $L^2$ on $\Delta_y\cap D$.
For these $y$, it extends holomorphically across the compact polar set $\Delta_y\setminus D$ to the open disc, by \cref{fact:removable}~\ref{it:polar-holomorphic}.
A neighbourhood in $H$ of the union of the circles $\partial\Delta_y$, $\lvert y\rvert\le\varepsilon$, lies in $V\cap D$.
Hence the function
\[
g(y,\zeta)=\frac1{2\pi i}\int_{\lvert\lambda\rvert=r}\frac{f(y,\lambda)}{\lambda-\zeta}\,d\lambda,\qquad\lvert y\rvert<\varepsilon,\ \lvert\zeta\rvert<r,
\]
is holomorphic on $N_s$.

For almost every $y$, Cauchy's formula for the extension of $f(y,\cdot)$ gives $g(y,\zeta)=f(y,\zeta)$ at all points of $N_s\cap D$ with this $y$.
Both functions are continuous on the open set $N_s\cap D$.
Since a set of full measure is dense, $g=f$ on $N_s\cap D$.
Thus the functions $g$ are local extensions of $f$.
Any two of them agree on the points of $D$ in the intersection of their domains, and hence on all of it by \ref{it:sec-dense}.
Together with $f$, the local extensions define a holomorphic function on $V$.
\end{proof}

\subsection{Plurisubharmonic functions and estimates}\label{subsec:across}

Let $D=G\setminus E$ be as in \cref{lem:cylinder}.
We show that a plurisubharmonic function on $D$ extends to $G$ if and only if it is locally bounded above near $E$, and that the Ohsawa--Takegoshi theorem on $G$ then gives the estimate \eqref{eq:ot} on $D$.
Let $s\in E$.
We say that a function $\varphi$ on a subset of $D$ is \emph{locally bounded above near $s$} if $s$ has a neighbourhood $N$ such that $\varphi$ is bounded above on the points of $N$ at which it is defined.

\begin{lemma}\label{lem:bounded-psh}
Let $D=G\setminus E$ be as in \cref{lem:cylinder}.
Let $\Omega\subset G$ be an open set, and let $\varphi$ be a plurisubharmonic function on $\Omega\cap D$.
Then $\varphi$ is the restriction of a plurisubharmonic function on $\Omega$ if and only if every point of $\Omega\cap E$ has a neighbourhood $N\subset\Omega$ such that $\varphi$ is bounded above on $N\cap D$.
The extension is unique.
\end{lemma}

\begin{proof}
A plurisubharmonic function on $\Omega$ is locally bounded above, because it is upper semicontinuous.
Two plurisubharmonic functions on $\Omega$ that agree on $\Omega\cap D$ agree almost everywhere, since $E$ has measure zero by \cref{prop:sections}~\ref{it:sec-dense}, and hence everywhere.
This proves the uniqueness and one implication.

Conversely, suppose that $\varphi$ is locally bounded above near every point of $\Omega\cap E$.
The idea is to extend the truncations of $\varphi$ along almost every complex line.
For an integer $j\ge1$, put $\varphi_j=\max(\varphi,-j)$ on $\Omega\cap D$.
This function is plurisubharmonic and bounded near every point of $\Omega$.
It therefore defines a locally bounded measurable function almost everywhere on $\Omega$.

Let $e\in\C^n$ be a unit vector.
Since $E$ has measure zero, Fubini's theorem shows that $E\cap L$ has area zero for almost every complex line $L$ in the direction $e$.
Fix one of these lines.
No connected component of $G\cap L$ is contained in $E$.
Since $E$ is polar on complex lines in $G$, the set $E\cap L$ is a closed polar subset of $G\cap L$.
The restriction of $\varphi_j$ to $\Omega\cap D\cap L$ is subharmonic and bounded near every point of $\Omega\cap L$.
By \cref{fact:removable}~\ref{it:polar-subharmonic}, it extends to a subharmonic function on $\Omega\cap L$.

Let $\theta\ge0$ be a smooth function with compact support in $\Omega$, and let $z_1,\dots,z_n$ be the coordinates of $\C^n$.
Since polar sets have area zero, the last step gives
\[
\int_{\Omega\cap L}\varphi_j\sum_{a,b=1}^n\frac{\partial^2\theta}{\partial z_a\partial\bar z_b}e_a\bar e_b\,dV_L\ge0
\]
for almost every line $L$ in the direction $e$.
Integration over these lines gives
\[
\int_\Omega\varphi_j\sum_{a,b=1}^n\frac{\partial^2\theta}{\partial z_a\partial\bar z_b}e_a\bar e_b\,dV\ge0 .
\]
Hence the Levi form of the distribution $\varphi_j$ on $\Omega$ is positive.
By \cite[Chapter~I, Theorem~5.8]{Dem}, there is a plurisubharmonic function $\psi_j$ on $\Omega$ that is equal to $\varphi_j$ almost everywhere.
On $\Omega\cap D$ both functions are plurisubharmonic, so $\psi_j=\varphi_j$ there.

The functions $\psi_j$ decrease with $j$ almost everywhere, and hence everywhere.
Their decreasing limit is plurisubharmonic on $\Omega$ and agrees with $\varphi$ on $\Omega\cap D$.
\end{proof}

\begin{lemma}\label{lem:transfer}
Let $D=G\setminus E$ be as in \cref{lem:cylinder}, and let $\varphi$ be a plurisubharmonic function on $D$ that is the restriction of a plurisubharmonic function $\widehat\varphi$ on $G$.
Let $1\le k\le n$, and let $H$ be a complex affine subspace of codimension $k$ that meets $D$.
Then every holomorphic function $f$ on $D\cap H$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ has a holomorphic extension $F$ to $D$ with the estimate \eqref{eq:ot}.
\end{lemma}

\begin{proof}
We extend $f$ to a holomorphic function $\widehat f$ on $G\cap H$ with the same weighted norm, and we apply the Ohsawa--Takegoshi theorem on $G$.

If $k=n$, then $H$ is a point of $D$, and we put $\widehat f=f$.
Let $k\le n-1$, and let $V$ be a connected component of $G\cap H$.
If $V$ does not meet $D$, we put $\widehat f=0$ on $V$.
Otherwise, $\widehat\varphi$ is bounded above on every compact set $K\subset V$, so $\lvert f\rvert^2$ is integrable on $K\cap D$.
By \cref{prop:sections}~\ref{it:sec-extension}, $f$ extends from $V\cap D$ to a holomorphic function $\widehat f$ on $V$.

These functions define a holomorphic function $\widehat f$ on $G\cap H$ with $\widehat f=f$ on $D\cap H$.
By \cref{prop:sections}~\ref{it:sec-dense}, $V\setminus D$ has measure zero for $dV_H$ if $V$ meets $D$.
Hence
\[
\int_{G\cap H}\lvert\widehat f\rvert^2e^{-\widehat\varphi}\,dV_H=\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H .
\]
By \cref{lem:cylinder}~\ref{it:cyl-interior}, $D$ is dense in $G$, so $G\subset\overline D$ and the diameters of $D$ and $G$ are equal.
By \cref{fact:ot} on $G$, there is a holomorphic function $F$ on $G$ with $F=\widehat f$ on $G\cap H$ whose weighted norm satisfies the estimate with the constant $C(k,\diam D)$.
The restriction of $F$ to $D$ satisfies \eqref{eq:ot}.
\end{proof}

\subsection{Bounded weights}\label{subsec:bounded-weights}

We prove the characterization of property~\OTb.

\begin{proof}[Proof of \cref{thm:bounded-weights}]
\ref{it:bw-lines} implies \ref{it:bw-form}.
By \cref{thm:schlicht}, we can take $G=\widehat D$ and $E=\widehat D\setminus D$.

\ref{it:bw-form} implies \ref{it:bw-property}.
Let $\varphi$ be a plurisubharmonic function on $D$ that is bounded above.
By \cref{lem:bounded-psh} with $\Omega=G$, it extends to a plurisubharmonic function on $G$.
By \cref{lem:transfer}, the estimate \eqref{eq:ot} holds for $\varphi$ and all complex affine subspaces that meet $D$.

\ref{it:bw-property} implies \ref{it:bw-lines}.
Apply property~\OTb\ with $\varphi=0$ and $k=n-1$.

\emph{The set $E$ and the envelope.}
Let $G$ and $E$ be as in \ref{it:bw-form}.
The set $E$ has measure zero by \cref{prop:sections}~\ref{it:sec-dense}.
Since \ref{it:bw-lines} holds, the envelope of holomorphy of $D$ is a domain $\widehat D$ of $\C^n$ by \cref{thm:schlicht}.
The inclusion $\widehat D\subset G$ is \cref{fact:envelope}~\ref{it:env-inclusion}.
\end{proof}
\section{Weights and the proof of the converse}\label{sec:weights}

We determine, for each plurisubharmonic weight separately, when the Ohsawa--Takegoshi theorem holds with this weight, and we deduce \cref{thm:converse}.
In \cref{subsec:one-weight}, we use condition \ref{it:bw-lines} of \cref{thm:bounded-weights}, the extension from complex lines for the weight $0$.
If $D$ satisfies it, then $\widehat D$ is a bounded pseudoconvex domain by \cref{thm:schlicht}, and $\widehat D\setminus D$ is relatively closed and polar on complex lines in $\widehat D$.
So the results of \cref{subsec:cylinders,subsec:across} apply with $G=\widehat D$ and $E=\widehat D\setminus D$.

\subsection{One weight at a time}\label{subsec:one-weight}

For a fixed weight, we compare extension from complex lines without an estimate with extension from points and with the Ohsawa--Takegoshi theorem for all complex affine subspaces.

\begin{theorem}\label{thm:one-weight}
Suppose that $D$ satisfies condition \ref{it:bw-lines} of \cref{thm:bounded-weights}, and let $\varphi$ be a plurisubharmonic function on $D$.
The following are equivalent.
\begin{enumerate}
\item\label{it:ow-lines} For every complex line $L$ that meets $D$, every holomorphic function $f$ on $D\cap L$ with $\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L<\infty$ is the restriction of a holomorphic function on $D$.
\item\label{it:ow-points} There is a constant $C_\varphi<\infty$ such that for every $p\in D$ with $\varphi(p)>-\infty$ there is a holomorphic function $F$ on $D$ with $F(p)=1$ and $\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le C_\varphi e^{-\varphi(p)}$.
\item\label{it:ow-psh} The function $\varphi$ is the restriction of a plurisubharmonic function on $\widehat D$.
\item\label{it:ow-ot} For every $1\le k\le n$ and every complex affine subspace $H$ of codimension $k$ that meets $D$, the following holds. Every holomorphic function $f$ on $D\cap H$ with $\int_{D\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ has a holomorphic extension $F$ to $D$ with the estimate \eqref{eq:ot}.
\end{enumerate}
\end{theorem}

Condition \ref{it:ow-lines} is condition \ref{it:conv-lines} of \cref{thm:converse} for the single weight $\varphi$.
The use of an extension from a point to bound a weight from above follows Chen, Wu and Wang \cite[Proposition~6.1]{CWW14}.

\begin{proof}
Condition \ref{it:ow-ot} implies \ref{it:ow-lines}, with $k=n-1$, and \ref{it:ow-points}, with $k=n$ and $f(p)=1$.
We show that each of \ref{it:ow-lines} and \ref{it:ow-points} implies \ref{it:ow-psh}, and that \ref{it:ow-psh} implies \ref{it:ow-ot}.
For the first two implications, we bound $\varphi$ near a point of $\widehat D\setminus D$ by its values near circles in $D$, with the maximum principle for the extended function (\cref{fig:circle}).

\emph{The bound to prove.}
By \cref{lem:bounded-psh} with $G=\Omega=\widehat D$, condition \ref{it:ow-psh} holds if every point $s\in\widehat D\setminus D$ has a neighbourhood $N$ such that $\varphi$ is bounded above on $N\cap D$.
Fix $s$, and apply \cref{lem:cylinder}~\ref{it:cyl-discs} with $H=\C^n$ to the domain $\widehat D$ and the set $\widehat D\setminus D$.
Take the resulting discs $\Delta_y\subset\widehat D$, $\lvert y\rvert\le\varepsilon$, in the direction $e$ and the cylinder $N_s$.
The union of the circles $\partial\Delta_y$ is a compact subset of $D$.
Choose $\rho>0$ such that its closed $\rho$-neighbourhood $T$ in $\C^n$ lies in $D$, and let $M$ be a finite upper bound of $\varphi$ on $T$.
Let $p\in N_s\cap D$ with $\varphi(p)>-\infty$, and let $\Delta_y$ be the disc that contains $p$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=butt]
  \fill[black!14,even odd rule] (0,0) circle (2.2) (0,0) circle (1.4);
  \draw (0,0) circle (1.8);
  \foreach \x/\y in {0.15/0.62,0.3/0.7,0.38/0.52,0.62/0.3,0.7/0.44,-0.1/-0.55,0.05/-0.68,0.12/-0.5}
    \fill (\x,\y) circle (0.7pt);
  \fill (-0.65,0.15) circle (1.6pt) node[below] {$p$};
  \draw[fill=black!32] (1.559,0.9) circle (0.4);
  \draw (0,0) ++(17:1.8) arc (17:43:1.8);
  \fill (1.559,0.9) circle (1.6pt);
  \draw (1.62,0.93) -- (2.75,1.35) node[right] {$b\in\partial\Delta_y$, \ $\lvert F(b)\rvert\ge\lvert F(p)\rvert=1$};
  \draw (1.92,0.72) -- (2.75,0.45) node[right] {disc of radius $\rho$ around $b$, contained in $D$};
  \draw (0.72,0.3) -- (2.75,-0.45) node[right] {points of $\Delta_y\setminus D$};
  \draw (1.45,-1.42) -- (2.75,-1.42) node[right] {$T\cap L$, where $\varphi\le M$};
  \node at (-0.75,-0.75) {$\Delta_y$};
\end{tikzpicture}
\caption{The proof of \cref{thm:one-weight} in the complex line $L$ that contains the disc $\Delta_y$ (schematic).
The set $\Delta_y\setminus D$ is polar and does not meet $T\cap L$.}\label{fig:circle}
\end{figure}

\emph{Proof that \ref{it:ow-lines} implies \ref{it:ow-psh}.}
Let $L=s+y+\C e$, and let $U$ be the connected component of $D\cap L$ that contains $p$.
It is a bounded domain in $L\cong\C$, and $\varphi$ is subharmonic on $U$.
We apply \cref{fact:ot} to the point $p$ of the planar domain $U$.
It gives a holomorphic function $f$ on $U$ with $f(p)=1$ and
\[
\int_U\lvert f\rvert^2e^{-\varphi}\,dV_L\le C_1e^{-\varphi(p)},\qquad C_1=C(1,\diam D) .
\]
The constant $C_1$ does not depend on $p$ and $y$, because the diameter of $U$ is at most that of $D$.
Put $f=0$ on the other connected components of $D\cap L$.
By \ref{it:ow-lines}, $f$ is the restriction of a holomorphic function on $D$.
This function extends to a holomorphic function $F$ on $\widehat D$.
By the maximum principle on the closed disc $\Delta_y\subset\widehat D$, there is a point $b\in\partial\Delta_y$ with $\lvert F(b)\rvert\ge\lvert F(p)\rvert=1$.
The disc $B_L(b,\rho)$ of $L$ with centre $b$ and radius $\rho$ lies in $T\cap L\subset D\cap L$.
On this disc, $F=f$ and $\varphi\le M$.
Hence the mean value inequality in $L$ gives
\begin{equation}\label{eq:circle-bound}
1\le\frac1{\pi\rho^2}\int_{B_L(b,\rho)}\lvert f\rvert^2\,dV_L
\le\frac{e^M}{\pi\rho^2}\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L
\le\frac{C_1}{\pi\rho^2}\,e^{M-\varphi(p)} .
\end{equation}
Therefore $\varphi(p)\le M+\log(C_1/(\pi\rho^2))$ for all $p\in N_s\cap D$.

\emph{Proof that \ref{it:ow-points} implies \ref{it:ow-psh}.}
Let $F$ be the function of \ref{it:ow-points} for the point $p$, and extend it to $\widehat D$.
By the maximum principle on the closed disc $\Delta_y$, there is a point $b\in\partial\Delta_y$ with $\lvert F(b)\rvert\ge1$.
The ball of $\C^n$ with centre $b$ and radius $\rho$, of volume $c_\rho$, lies in $T$.
The mean value inequality in $\C^n$ gives $1\le c_\rho^{-1}C_\varphi e^{M-\varphi(p)}$. Hence $\varphi(p)\le M+\log(C_\varphi/c_\rho)$ for all $p\in N_s\cap D$.

\emph{Proof that \ref{it:ow-psh} implies \ref{it:ow-ot}.}
This is \cref{lem:transfer} with $G=\widehat D$ and $E=\widehat D\setminus D$.
\end{proof}

\subsection{Extension of holomorphic functions}\label{subsec:psh-to-holomorphic}

The domain $G$ in condition \ref{it:conv-form} of \cref{thm:converse} is not assumed to be the envelope of holomorphy of $D$.
\Cref{lem:psh-gives-holomorphic} shows that it is.
Cegrell \cite[Theorem~5.5~(4)]{Ce78} proved in a more general setting that the extension of plurisubharmonic functions implies that of holomorphic functions.
To prove it, we bound a holomorphic function $h$ near $E$ by extending $\log\lvert h\rvert$, and we apply \cref{prop:sections}.

\begin{lemma}\label{lem:psh-gives-holomorphic}
Let $D=G\setminus E$, where $G$ is a bounded pseudoconvex domain and $E\ne G$ is a relatively closed subset of $G$ that is polar on complex lines in $G$.
Suppose that every plurisubharmonic function on $D$ is the restriction of a plurisubharmonic function on $G$.
Then every holomorphic function on $D$ is the restriction of a holomorphic function on $G$, and $G=\widehat D$.
\end{lemma}

\begin{proof}
Let $h$ be a holomorphic function on $D$ that is not identically zero.
The plurisubharmonic function $\log\lvert h\rvert$ on $D$ extends to $G$, so it is bounded above on $K\cap D$ for every compact set $K\subset G$.
Hence $\lvert h\rvert^2$ is integrable on $K\cap D$.
By \cref{prop:sections}~\ref{it:sec-extension} with $H=\C^n$ and $V=G$, $h$ is the restriction of a holomorphic function on $G$.

By \cref{thm:bounded-weights}, $\widehat D$ is a domain of $\C^n$ with $D\subset\widehat D\subset G$.
Every holomorphic function on $D$ extends to $G$, so $G\subset\widehat D$ by the maximality of the envelope of holomorphy (\cref{fact:envelope}~\ref{it:env-maximal}).
\end{proof}

\subsection{Proof of the converse}\label{subsec:proof-converse}

We combine \cref{thm:one-weight} for all weights with \cref{thm:bounded-weights}.

\begin{proof}[Proof of \cref{thm:converse}]
\emph{Proof that \ref{it:conv-ot} implies \ref{it:conv-lines}.}
Condition \ref{it:conv-ot} contains \ref{it:conv-lines} as the case $k=n-1$, without the estimate.

\emph{Proof that \ref{it:conv-lines} implies \ref{it:conv-ot} and \ref{it:conv-form}.}
For $\varphi=0$, condition \ref{it:conv-lines} is condition \ref{it:bw-lines} of \cref{thm:bounded-weights}.
Hence \cref{thm:one-weight} applies to every plurisubharmonic function $\varphi$ on $D$.
There, \ref{it:ow-lines} implies \ref{it:ow-ot}, which gives \ref{it:conv-ot}.
It also implies \ref{it:ow-psh}, so $\varphi$ extends to $\widehat D$.
By \cref{thm:schlicht}, \ref{it:conv-form} holds with $G=\widehat D$ and $E=\widehat D\setminus D$, where $E\ne G$ because $D$ is not empty.

\emph{Proof that \ref{it:conv-form} implies \ref{it:conv-lines}.}
By \cref{thm:bounded-weights}, $D$ satisfies condition \ref{it:bw-lines} of that theorem, and $D\subset\widehat D\subset G$.
Let $\varphi$ be a plurisubharmonic function on $D$, and let $\widehat\varphi$ be a plurisubharmonic function on $G$ with $\widehat\varphi=\varphi$ on $D$.
The restriction of $\widehat\varphi$ to $\widehat D$ is plurisubharmonic.
By \cref{thm:one-weight}, where \ref{it:ow-psh} implies \ref{it:ow-lines}, condition \ref{it:conv-lines} holds for the weight $\varphi$.

\emph{Uniqueness.}
By \cref{lem:psh-gives-holomorphic}, $G=\widehat D$ is the envelope of holomorphy of $D$.
In particular, $G$ and $E=G\setminus D$ are determined by $D$.
By \cref{thm:schlicht}, $D\subset\widehat D\subset\overline D$.
\end{proof}

\subsection{Bergman kernels of sections}\label{subsec:fibre-kernels}

Berndtsson proved that the Bergman kernels of the sections of a pseudoconvex domain vary plurisubharmonically \cite[Theorem~1.1]{Be06}.
This holds on every domain with property~\OT.
For a bounded open set $U\subset\C^k$ and a plurisubharmonic function $\psi$ on $U$, put
\[
K_{U,\psi}(z)=\sup\Bigl\{\lvert f(z)\rvert^2:\ f\text{ holomorphic on }U,\ \int_U\lvert f\rvert^2e^{-\psi}\,dV\le1\Bigr\},\qquad z\in U,
\]
the diagonal of the weighted Bergman kernel.

\begin{corollary}\label{cor:fibre-kernels}
Let $m,k\ge1$, let $D\subset\C^m\times\C^k$ be a bounded domain with property~\OT, and let $\varphi$ be a plurisubharmonic function on $D$.
For $t\in\C^m$, put $D_t=\{z\in\C^k:(t,z)\in D\}$ and $\varphi_t=\varphi(t,\cdot)$.
Then the function
\[
(t,z)\longmapsto\log K_{D_t,\varphi_t}(z),
\]
with $\log0=-\infty$, is plurisubharmonic on $D$.
The same holds if $D$ has property~\OTb\ and $\varphi$ is bounded above.
\end{corollary}

\begin{proof}
In both cases, $G=\widehat D$ is a bounded pseudoconvex domain, $E=G\setminus D$ is polar on complex lines in $G$, and $\varphi$ extends to a plurisubharmonic function $\widehat\varphi$ on $G$ (\cref{thm:converse,thm:bounded-weights,thm:schlicht,lem:bounded-psh}).
Let $(t,z)\in D$.
We show that $K_{D_t,\varphi_t}(z)=K_{G_t,\widehat\varphi_t}(z)$.
Restriction from $G_t$ to $D_t$ does not increase the weighted norm, so the left side is at least the right side.
Conversely, let $f$ be holomorphic on $D_t$ with $\int_{D_t}\lvert f\rvert^2e^{-\varphi_t}\,dV\le1$.
Since $\widehat\varphi$ is bounded above on compact subsets of $G$, the function $\lvert f\rvert^2$ is integrable on $A\cap D_t$ for every compact set $A\subset G_t$.
By \cref{prop:sections}, $f$ extends holomorphically to every component of $G_t$ that meets $D_t$, and the extension has the same weighted norm, because the points of such a component outside $D_t$ form a set of measure zero.
We extend $f$ by zero to the other components.
This gives the other inequality.
If $\varphi$ is identically $-\infty$, all kernels vanish, and the function in the statement is identically $-\infty$.
Otherwise, Berndtsson's theorem on $G$ with the weight $\widehat\varphi$ gives the assertion.
\end{proof}

The straight slit of \cref{ex:slit} shows that the conclusion can fail because of a single section on a domain without property~\OTb\ (\cref{rem:slit-kernels}).
\section{The removed set}\label{sec:removed-set}

We bound the Hausdorff dimension of a set $E$ that is polar on complex lines in a bounded pseudoconvex domain $G$.

\subsection{The part outside the envelope of holomorphy}\label{subsec:outside-envelope}

\begin{remark}\label{rem:pluripolar-part}
Let $D=G\setminus E$ be as in condition \ref{it:bw-form} of \cref{thm:bounded-weights}, so that $D\subset\widehat D\subset G$.
The set $G\setminus\widehat D$ is the largest subset $A$ of $E$ that is relatively closed in $G$ and for which $G\setminus A$ is pseudoconvex.
Indeed, for such a set $A$, the component of $G\setminus A$ that contains $D$ is a pseudoconvex domain, and it contains $\widehat D$ by \cref{fact:envelope}~\ref{it:env-inclusion}.

The set $G\setminus\widehat D$ is pluripolar.
Indeed, by \cref{prop:sections}~\ref{it:sec-extension} with $H=\C^n$, every $L^2$ holomorphic function on $D$ extends to $G$.
The same then holds for $\widehat D$ in place of $D$, and $G\setminus\widehat D\subset E$ has measure zero.
So the Bergman kernel of $\widehat D$ is the restriction of that of $G$, and it is bounded near every point of $G\setminus\widehat D$.
By a lemma of Pflug and Zwonek \cite[Lemma~11]{PZ00}, the complement of a bounded pseudoconvex domain is pluripolar near a boundary point at which the Bergman kernel is bounded.
\end{remark}

\subsection{Hausdorff dimension}\label{subsec:dimension}

\Cref{prop:dimension} bounds the dimension of $E$.

\begin{proposition}\label{prop:dimension}
Let $D=G\setminus E$, where $G$ is a bounded pseudoconvex domain and $E\ne G$ is a relatively closed subset of $G$ that is polar on complex lines in $G$.
Then $E$ has Hausdorff dimension at most $2n-2$.
More precisely, no compact subset of $E$ carries a nonzero Radon measure $\mu$ with
\begin{equation}\label{eq:energy}
\iint\frac{1+\log^+(1/\lvert x-x'\rvert)}{\lvert x-x'\rvert^{2n-2}}\,d\mu(x)\,d\mu(x')<\infty .
\end{equation}
\end{proposition}

\begin{proof}
Suppose that the Hausdorff dimension of $E$ is greater than $2n-2$.
Then a compact subset $K$ of $E$ has positive $\sigma$-dimensional Hausdorff measure for some $\sigma>2n-2$.
By Frostman's lemma \cite[Theorem~8.8]{Ma95}, $K$ carries a nonzero measure $\mu$ with $\mu(B(x,\rho))\le\rho^\sigma$ for all balls, and \eqref{eq:energy} holds for $\mu$.
Hence it suffices to prove the second assertion.

Let $\mu$ be a nonzero measure on a compact set $K\subset E$ with \eqref{eq:energy}.
After restricting and normalizing $\mu$, we may assume that $\mu$ is a probability measure and that $\diam K<1$.
Let $J$ be the integral in \eqref{eq:energy}.
We average $\mu$ over thin tubes around complex lines and show that many lines carry a limit measure of finite logarithmic energy.

\emph{Projections.}
Let $\tau$ be the invariant probability measure on the unit sphere $\Sigma$ of $\C^n$.
For $e\in\Sigma$, let $\pi_e$ be the orthogonal projection of $\C^n$ onto $e^\perp\cong\C^{n-1}$, and let $da$ be the Lebesgue measure of $e^\perp$.
There is a constant $c_n$, which depends only on $n$, such that for $0\ne x\in\C^n$ and $\rho>0$, we have
\begin{equation}\label{eq:projection-measure}
\tau(\{e\in\Sigma:\lvert\pi_e(x)\rvert<\rho\})\le c_n\min\bigl(1,(\rho/\lvert x\rvert)^{2n-2}\bigr) .
\end{equation}
Indeed, $\lvert\pi_e(x)\rvert^2=\lvert x\rvert^2-\lvert\langle x,e\rangle\rvert^2$.
Moreover, the set of $e\in\Sigma$ with $1-\lvert\langle x/\lvert x\rvert,e\rangle\rvert^2<\rho^2/\lvert x\rvert^2$ is the preimage in $\Sigma$ of a ball of radius comparable to $\rho/\lvert x\rvert$ in the complex projective space of real dimension $2n-2$.

\emph{Averages over tubes.}
For $0<t\le1$, let $\chi_t$ be the indicator function of the ball of radius $t$ in $\C^{n-1}$, divided by its volume $\kappa t^{2n-2}$.
For $e\in\Sigma$ and $a\in e^\perp$, let $\mu^t_{e,a}$ be the measure $\chi_t(\pi_e(x)-a)\,d\mu(x)$ on $K$, and let $m_t(e,a)$ be its mass.
Then $\int_{e^\perp}m_t(e,a)\,da=1$.
Let $R_K$ be an upper bound of $\lvert x\rvert+1$ on $K$.
Then $m_t(e,a)=0$ if $\lvert a\rvert>R_K$.
For $x,x'\in K$, we have
\[
\int_{e^\perp}\chi_t(\pi_e(x)-a)\chi_t(\pi_e(x')-a)\,da\le
\begin{cases}
(\kappa t^{2n-2})^{-1}&\text{if }\lvert\pi_e(x-x')\rvert<2t,\\
0&\text{otherwise.}
\end{cases}
\]
By \eqref{eq:projection-measure}, there is a constant $c$, which depends only on $n$, such that the integral of the right side over $e\in\Sigma$ is at most $c\,\lvert x-x'\rvert^{-(2n-2)}$.
For a measure $\lambda$ on $K$, put
\[
I(\lambda)=\iint\log\frac1{\lvert x-x'\rvert}\,d\lambda(x)\,d\lambda(x') .
\]
The kernel of $I$ is positive on $K\times K$, because $\diam K<1$.
By Fubini's theorem,
\begin{equation}\label{eq:average-energy}
\int_\Sigma\int_{e^\perp}\bigl(I(\mu^t_{e,a})+m_t(e,a)^2\bigr)\,da\,d\tau(e)\le cJ
\qquad\text{for all }0<t\le1 .
\end{equation}

\emph{A set of parameters of measure bounded below.}
Let $\beta$ be the volume of the ball of radius $R_K$ in $\C^{n-1}$, and put $c_0=1/(2\beta)$.
The integral of $m_t$ over all pairs $(e,a)$ for $da\,d\tau(e)$ is $1$, and its integral over $\{m_t<c_0\}$ is at most $\tfrac12$.
So its integral over $\{m_t\ge c_0\}$ is at least $\tfrac12$.
By the Cauchy--Schwarz inequality and \eqref{eq:average-energy}, the set $\{m_t\ge c_0\}$ has measure at least $\eta=1/(4cJ)$.
Put $\Lambda=2cJ/\eta$.
By \eqref{eq:average-energy}, the set of pairs at which the integrand is greater than $\Lambda$ has measure at most $\eta/2$.
Therefore the set
\[
P_t=\{(e,a):m_t(e,a)\ge c_0,\ I(\mu^t_{e,a})+m_t(e,a)^2\le\Lambda\}
\]
has measure at least $\eta/2$ for every $0<t\le1$.
All sets $P_t$ lie in the set $\{\lvert a\rvert\le R_K\}$ of finite measure.
So the set $P$ of the pairs $(e,a)$ that belong to $P_{1/j}$ for infinitely many integers $j\ge1$ has measure at least $\eta/2$.

\emph{The limit measures.}
Let $(e,a)\in P$.
A subsequence of the measures $\mu^{1/j}_{e,a}$ with $(e,a)\in P_{1/j}$ converges weakly to a measure $\lambda$ on $K$.
The masses of these measures lie in $[c_0,\sqrt\Lambda]$, so $\lambda\ne0$.
The support of $\mu^t_{e,a}$ lies in $\{x\in K:\lvert\pi_e(x)-a\rvert\le t\}$, so $\lambda$ is carried by the compact set $K\cap(a+\C e)$.
The kernel $\log(1/\lvert x-x'\rvert)$ is lower semicontinuous and positive on $K\times K$, so $I(\lambda)\le\Lambda$.
On the line $a+\C e$, this kernel is the logarithmic kernel of the plane.
So $K\cap(a+\C e)$ carries a nonzero measure of finite logarithmic energy, and it is not polar.

\emph{Conclusion.}
Let $(e,a)\in P$ and $L=a+\C e$.
The open set $G\cap L$ has at most countably many connected components, and the subset $K\cap L$ of $E$ is not polar.
So $V\cap E$ is not polar for some connected component $V$ of $G\cap L$.
Since $E$ is polar on complex lines in $G$, we have $V\subset E$, and $E\cap L$ has positive area.
But $E$ has measure zero by \cref{prop:sections}~\ref{it:sec-dense}.
By Fubini's theorem, for every $e\in\Sigma$ the set of $a\in e^\perp$ for which $E\cap(a+\C e)$ has positive area has measure zero.
Hence $P$ has measure zero, a contradiction.
\end{proof}

\subsection{The bound is attained}\label{subsec:proof-size}

The bound from \cref{prop:dimension} is attained even among domains with property~\OT.

\begin{corollary}\label{cor:size}
Let $D=G\setminus E$ satisfy condition \ref{it:conv-form} of \cref{thm:converse}.
Then $E$ has Lebesgue measure zero and Hausdorff dimension at most $2n-2$.
For every $n\ge2$ there is such a domain $D\subset\C^n$ with $E$ of positive $(2n-2)$-dimensional Hausdorff measure.
\end{corollary}

\begin{proof}
The set $E$ has Lebesgue measure zero by \cref{prop:sections}~\ref{it:sec-dense} and Hausdorff dimension at most $2n-2$ by \cref{prop:dimension}.

For the second assertion, let $D\subset\C^n$ be the bounded complete K\"ahler domain of \cite[Example~8.4]{A26}.
By \cite[Theorem~1.1]{A26}, whose constant can be chosen as $C(k,\diam D)$, $D$ has property~\OT.
By \cref{thm:converse}, $D=G\setminus E$ as in condition \ref{it:conv-form} of that theorem.
By \cref{lem:psh-gives-holomorphic}, $G$ is a pseudoconvex domain that contains $D$ and to which every holomorphic function on $D$ extends.
By \cite[Corollary~1.3]{A26}, there is only one domain with these properties.
By \cite[Example~8.4~(b)]{A26}, the $(2n-2)$-dimensional Hausdorff measure of its subset $G\setminus D=E$ is positive.
In particular, $E$ has Hausdorff dimension exactly $2n-2$.
\end{proof}
\section{A single test weight}\label{sec:test-weight}

We show that one weight decides whether $D$ has property~\OT.
The proof uses that the weights that extend to $\widehat D$ form a closed set among those in $L^1_{\mathrm{loc}}(D)$.
Let $\mathcal P$ be the set of plurisubharmonic functions on $D$ that are not identically $-\infty$, with the topology of $L^1_{\mathrm{loc}}(D)$.

\begin{lemma}\label{lem:closed}
Suppose that $D$ has property~\OTb.
Let $\mathcal X\subset\mathcal P$ be the set of the functions $\varphi$ that satisfy condition \ref{it:ow-lines} of \cref{thm:one-weight}.
\begin{enumerate}
\item\label{it:closed-restrictions} The set $\mathcal X$ consists of the restrictions to $D$ of the plurisubharmonic functions on $\widehat D$ that are not identically $-\infty$. It contains every function in $\mathcal P$ that is bounded above. If $\varphi\in\mathcal X$, $\psi\in\mathcal P$ and $\psi\le\varphi+c$ for a real number $c$, then $\psi\in\mathcal X$.
\item\label{it:closed-closed} The set $\mathcal X$ is closed in $\mathcal P$.
\end{enumerate}
\end{lemma}

Part \ref{it:closed-closed} is close to a theorem of Cegrell on the restriction map from the plurisubharmonic functions on a domain to those on a smaller domain: if this map is injective, its image is closed if and only if suprema on compact sets are controlled \cite[Theorem~4.7]{Ce78}.

\begin{proof}
\ref{it:closed-restrictions} By \cref{thm:bounded-weights}, the results of \cref{sec:weights} apply to $D$.
The first assertion is the equivalence of \ref{it:ow-lines} and \ref{it:ow-psh} in \cref{thm:one-weight}.
By \cref{lem:bounded-psh}, a function in $\mathcal P$ belongs to $\mathcal X$ if and only if it is locally bounded above near $\widehat D\setminus D$.
This gives the other two assertions.

\ref{it:closed-closed} Let $\varphi_i\in\mathcal X$, $i\ge1$, converge to $\varphi\in\mathcal P$ in $L^1_{\mathrm{loc}}(D)$.
We bound the functions $\varphi_i$ uniformly near a point $s\in\widehat D\setminus D$.
Let $\Delta_y$, $N_s$, $\rho$ and $T$ be as in the proof of \cref{thm:one-weight}.
Let $c_\rho$ be the volume of a ball of radius $\rho$ in $\C^n$.
The sequence $\varphi_i$ is bounded in $L^1(T)$, so the mean value inequality gives
\[
\varphi_i(b)\le M':=\frac1{c_\rho}\sup_{l\ge1}\int_T\lvert\varphi_l\rvert\,dV<\infty
\]
for all $i$ and all points $b$ of these circles.
Let $\widehat\varphi_i$ be the plurisubharmonic extension of $\varphi_i$ to $\widehat D$.
On the closed disc $\Delta_y\subset\widehat D$, it is subharmonic, and it is at most $M'$ on $\partial\Delta_y$.
By the maximum principle, $\varphi_i\le M'$ on $N_s\cap D$ for all $i$.
A subsequence converges to $\varphi$ almost everywhere on $N_s\cap D$, so $\varphi\le M'$ almost everywhere on this open set.
By the mean value inequality, $\varphi\le M'$ everywhere on $N_s\cap D$.
Hence $\varphi\in\mathcal X$ by \cref{lem:bounded-psh}.
\end{proof}

\begin{theorem}\label{thm:test-weight}
Let $(K_j)_{j\ge1}$ be compact subsets of $D$ with $K_j\subset\interior K_{j+1}$ and $\bigcup_jK_j=D$.
Let $(u_j)_{j\ge1}$ be a dense sequence in $\mathcal P$.
Let $a_j>\sup_{K_j}u_j$ be real numbers, and put
\begin{equation}\label{eq:test-weight}
v_D=\sum_{j\ge1}\max(u_j-a_j,0) .
\end{equation}
Then $v_D$ is a nonnegative, locally bounded plurisubharmonic function on $D$.
The domain $D$ has property~\OT\ if and only if condition \ref{it:conv-lines} of \cref{thm:converse} holds for the single weight $\varphi=v_D$.
\end{theorem}

Sequences $(u_j)$ as in the theorem exist, because $\mathcal P$ is a subset of the separable metric space $L^1_{\mathrm{loc}}(D)$.

\begin{proof}
For $j\ge i$, the $j$-th term of \eqref{eq:test-weight} vanishes on $K_i$, so the sum is locally finite.
Each term is plurisubharmonic, nonnegative and locally bounded, which gives the properties of $v_D$.

If $D$ has property~\OT, then condition \ref{it:conv-lines} of \cref{thm:converse} holds for every weight.
Conversely, suppose that it holds for $v_D$.
Since $v_D\ge0$, we have $\int_{D\cap L}\lvert f\rvert^2e^{-v_D}\,dV_L\le\int_{D\cap L}\lvert f\rvert^2\,dV_L$ for every complex line $L$ and every holomorphic function $f$ on $D\cap L$.
So the condition also holds for the weight $0$, which is condition \ref{it:bw-lines} of \cref{thm:bounded-weights}.
Hence $D$ has property~\OTb.
By \cref{thm:one-weight}, $v_D$ extends to $\widehat D$.
Since $u_j\le a_j+v_D$, \cref{lem:closed}~\ref{it:closed-restrictions} shows that every $u_j$ extends to $\widehat D$.
The sequence $(u_j)$ is dense, so by \cref{lem:closed}~\ref{it:closed-closed} every function in $\mathcal P$ extends to $\widehat D$.
The constant $-\infty$ also extends.
By \cref{thm:one-weight}, condition \ref{it:conv-lines} of \cref{thm:converse} holds for every weight.
Hence $D$ has property~\OT.
\end{proof}
\section{Why bounded weights do not suffice}\label{sec:separation}

We prove \cref{thm:separation} by constructing a compact set and a plurisubharmonic function on its complement.
Each line section of the set is polar.
The function takes arbitrarily large values near each point of the set and vanishes near the boundary of the ball.

\subsection{A function at one scale}
We first build a function that is positive on a small ball and vanishes outside a larger one.
Only near a set with finite line sections can it fail to be plurisubharmonic.
Write $B_r=B(0,r)\subset\C^n$, $n\ge2$, and $A[t]=\{z:\dist(z,A)\le t\}$ for the closed $t$-neighbourhood of a set $A\subset\C^n$.

\begin{lemma}\label{lem:one-scale}
There are $0<\kappa<1/4$, a nonempty compact set $X\subset\partial B_1$, and a positive integer $m$ with the following properties.
Every complex line meets $X$ in at most $m$ points.
For every $\varepsilon>0$ there is a nonnegative smooth function $b$ on $\C^n$ with compact support in $B_{3/2}$ such that $b\ge1$ on $\overline B_\kappa$ and $b$ is plurisubharmonic on $\{z:\dist(z,X)>\varepsilon\}$.
\end{lemma}

\begin{proof}
We add functions supported in thin strips, composed with polynomials that are nonconstant on every complex line.
Inside a region $R$ bounded by the strips we take a regularized maximum with a constant, and outside the unit ball we cut the sum off.
Put $a=1/(4\sqrt n)$ and $\kappa=a/2$.
Define the polynomials
\[
P(z)=\frac{a}{4n}\sum_{j=1}^n z_j^{j+1},\qquad q_\ell(z)=z_\ell+P(z)\quad(1\le\ell\le n).
\]
Let $\mathcal P$ consist of $\pm q_\ell-a$ and $\pm i q_\ell-a$ for $1\le\ell\le n$.
Set
\[
R=\{z\in B_1:\operatorname{Re}\sigma(z)<0\text{ for all }\sigma\in\mathcal P\},\qquad
X=\partial B_1\cap\bigcup_{\sigma\in\mathcal P}\{\operatorname{Re}\sigma=0\}.
\]
On $\overline B_1$, we have $\lvert P\rvert\le a/4$, so $\overline B_\kappa\subset R$.
If all the real parts are nonpositive at a point of $\overline B_1$, then $\lvert q_\ell\rvert\le\sqrt2\,a$ and $\lvert z_\ell\rvert\le(\sqrt2+1/4)a<2a$ for every $\ell$.
Hence $\overline R\subset B_{1/2}$, and at each point of $\partial R$ at least one of the real parts vanishes.
The set $X$ is compact and nonempty because $\operatorname{Re}q_1$ takes values above and below $a$ on $\partial B_1$.

On a line $x+\zeta\xi$ with $\xi\ne0$, let $\nu$ be the largest index with $\xi_\nu\ne0$.
Only the term $z_\nu^{\nu+1}$ of the sum contributes to the coefficient of $\zeta^{\nu+1}$.
Thus every $\sigma\in\mathcal P$ has degree $\nu+1$ on the line.
If the line cuts $\partial B_1$ in a circle, then $\operatorname{Re}\sigma$ restricts to a trigonometric polynomial of degree at most $n+1$ that is not identically zero.
Indeed, otherwise the harmonic function $\operatorname{Re}\sigma$ would vanish on the enclosed disc and $\sigma$ would be constant on the line.
There are at most $2(n+1)$ zeros on the circle for each of the $4n$ polynomials.
Thus $m=8n(n+1)$ suffices, including for lines tangent to the sphere or missing it.

Choose a smooth convex nondecreasing function $\chi$ that vanishes on $(-\infty,0]$ and is positive on $(0,\infty)$.
For example, integrate $e^{-1/s}$ from zero for $s>0$.
For $\delta>0$, put $\lambda=\pi/(2\delta)$ and define
\[
b_\delta(w)=\begin{cases}
\chi(\operatorname{Re}e^{-i\lambda w})&\lvert \operatorname{Re}w\rvert<\delta,\\
0&\lvert \operatorname{Re}w\rvert\ge\delta.
\end{cases}
\]
This function is smooth and subharmonic on $\C$ and positive in the open strip.
Indeed, $\operatorname{Re}e^{-i\lambda w}=e^{\lambda\operatorname{Im}w}\cos(\lambda\operatorname{Re}w)$ is harmonic and negative just outside either edge of the strip, so the first formula also holds near each edge.
The function $s_\delta=\sum_{\sigma\in\mathcal P}b_\delta\circ\sigma$ is smooth and plurisubharmonic and is positive on $\partial R$.
By compactness, choose $c>0$ with $cs_\delta>3$ on $\partial R$.
Fix a smooth convex regularization $M$ of the maximum, nondecreasing in both variables, such that $M(s,t)\ge\max(s,t)$ and $M(s,t)=\max(s,t)$ whenever $\lvert s-t\rvert\ge1$.
For instance, average $\max(s,t+\tau)$ against an even smooth probability density in $\tau$ supported in $(-1,1)$.
Convolution in the difference variable gives smoothness and Jensen's inequality gives the lower bound.
Set
\[
v=\begin{cases}M(cs_\delta,1)&\text{in }R,\\ cs_\delta&\text{outside }R.\end{cases}
\]
The formulas agree near $\partial R$, so $v$ is smooth and plurisubharmonic and $v\ge1$ on $\overline B_\kappa$.
\Cref{fig:one-scale} shows the supports.

Given $\varepsilon>0$, compactness and the definition of $X$ allow us to choose $\delta\in(0,1/4)$ so that
\[
\left\{z:\bigl\lvert\lvert z\rvert-1\bigr\rvert\le\delta,\quad
\min_{\sigma\in\mathcal P}\lvert \operatorname{Re}\sigma(z)\rvert\le\delta\right\}
\subset\{z:\dist(z,X)<\varepsilon\}.
\]
For this $\delta$ and the corresponding $c$, multiply $v$ by a smooth cutoff between zero and one that equals one for $\lvert z\rvert\le1-\delta$ and zero for $\lvert z\rvert\ge1+\delta$.
On the closed transition annulus, we have $v=cs_\delta$ since $\overline R\subset B_{1/2}$.
At each point of this annulus outside the displayed set, all the strip functions vanish in a neighbourhood.
Thus the product $b$ has the stated properties.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.4]
  \fill[gray!25,even odd rule] (0,0) circle (1.12) (0,0) circle (0.88);
  \begin{scope}
    \clip (0,0) circle (1.3);
    \foreach \c in {-0.36,0.36} {
      \fill[gray!55] (\c-0.035,-1.4) rectangle (\c+0.035,1.4);
      \fill[gray!55] (-1.4,\c-0.035) rectangle (1.4,\c+0.035);
    }
  \end{scope}
  \draw (0,0) circle (1);
  \draw[dashed] (0,0) circle (0.14);
  \foreach \c in {-0.36,0.36} {
    \foreach \sg in {-1,1} {
      \draw[thick] (\c,{\sg*sqrt(1-\c*\c)}) circle (0.1);
      \fill (\c,{\sg*sqrt(1-\c*\c)}) circle (0.022);
      \draw[thick] ({\sg*sqrt(1-\c*\c)},\c) circle (0.1);
      \fill ({\sg*sqrt(1-\c*\c)},\c) circle (0.022);
    }
  }
  \node at (0,0.24) {$R$};
  \node at (0,-0.02) {\small$\overline B_\kappa$};
  \node[right] at (1.02,0.72) {$\partial B_1$};
  \node[right] at (0.47,1.02) {$X$};
  \draw[->,>=stealth] (0.52,1.0) -- (0.4,0.95);
  \node[left] at (-1.15,0) {\small$1-\delta\le\lvert z\rvert\le1+\delta$};
\end{tikzpicture}
\caption{The function $b$ of \cref{lem:one-scale}, schematic.
The dark strips are the sets $\{\lvert\operatorname{Re}\sigma\rvert<\delta\}$, $\sigma\in\mathcal P$, which carry $cs_\delta$ and bound the region $R$.
The cutoff acts in the light annulus.
The function $b$ can fail to be plurisubharmonic only where the strips cross the annulus, that is, in the small discs around the points of $X$.}\label{fig:one-scale}
\end{figure}

\subsection{The limiting compact set}
We choose the scales to make the limiting sections polar.
We can then confine the failure of plurisubharmonicity at each scale to a region where functions at the next scale are positive.

\begin{lemma}\label{lem:line-cover}
Let $A\subset B_{3/2}$ be nonempty and compact, and suppose every complex line meets $A$ in at most $m_A$ points for some positive integer $m_A$.
For every $r>0$ there is $\eta>0$ such that, for $0\le t\le\eta$ and every complex line $L$, the set $A[t]\cap L$ is covered by at most $m_A$ discs of radius $r$ in $L$ with centres in $A[t]\cap L$.
\end{lemma}

\begin{proof}
Otherwise there are $t_j\in[0,1/j]$ and lines $L_j$ for which the stated cover of $A[t_j]\cap L_j$ does not exist.
Choose points in that section successively outside the preceding open discs of radius $r$ about the chosen points.
This gives $m_A+1$ points in $A[t_j]\cap L_j$ separated pairwise by at least $r$.
A subsequence of the tuples converges to $m_A+1$ distinct collinear points of $A$, a contradiction.
Indeed, the matrix of differences from the first point has complex rank at most one, a closed condition.
\end{proof}

\begin{proposition}\label{prop:singular-weight}
For $\kappa$ as in \cref{lem:one-scale}, there are a nonempty compact set $E\subset\{8/9\le\lvert z\rvert\le10/9\}$ and a nonnegative smooth plurisubharmonic function $u$ on $\C^n\setminus E$ with the following properties.
The intersection of $E$ with every complex line is polar.
We have $u\ge1$ on $\overline B_\kappa$ and $u=0$ outside $B_{3/2}$.
The function $u$ is unbounded above in every neighbourhood of every point of $E$.
\end{proposition}

\begin{proof}
\emph{Choice of scales.}
Use $X,m,\kappa$ from \cref{lem:one-scale}.
Set $\rho_0=1$, $Y_0=\{0\}$, and $X_0=X$.
We choose finite nonempty sets $Y_j$ and radii $\rho_j$, and put
\[
X_j=\bigcup_{y\in Y_j}(y+\rho_jX),\qquad m_j=m\,\#Y_j.
\]
Each line meets $X_j$ in at most $m_j$ points because translations and dilations preserve complex lines.
Given $X_j$, apply \cref{lem:line-cover} with $r_j=\exp(-(j+1)^3m_j)$ and $m_A=m_j$ to obtain $\eta_j$.
Choose $0<\rho_{j+1}\le\min(\rho_j/10,\eta_j/2)$.
Choose a finite set $Y_{j+1}\subset X_j$ whose open balls of radius $\kappa\rho_{j+1}/4$ cover $X_j$.
This defines $X_{j+1}$.
Thus $m_j$ and $r_j$ are fixed before we choose the next radius and the new centres.

Every point of $X_{j+1}$ lies at distance at most $\rho_{j+1}$ from $X_j$, and every point of $X_j$ lies at distance at most $2\rho_{j+1}$ from $X_{j+1}$.
Since $X_0\subset\partial B_1$ and $\sum_{j\ge1}\rho_j\le1/9$, all $X_j$ lie in the stated closed shell.
The Hausdorff distances between successive sets are summable, and the $X_j$ converge in Hausdorff distance to a nonempty compact set $E$ in that shell.
For every $\ell>j$, each point of $X_\ell$ is within $\sum_{k=j+1}^{\ell}\rho_k\le 10\rho_{j+1}/9$ of $X_j$.
In particular,
\[
E\subset X_j[2\rho_{j+1}]\subset X_j[\eta_j].
\]

\emph{Polar sections.}
Fix a complex line $L$ meeting $E$.
For each $j$, cover $X_j[2\rho_{j+1}]\cap L$ by discs of radius $r_j$ as in \cref{lem:line-cover}, with centres $a_{j,k}$ for $1\le k\le N_j\le m_j$.
The norms of the centres are at most $10/9+1/5<3/2$.
On $L\cap B_3$, consider
\[
\psi(z)=\sum_{j\ge0}\frac1{(j+1)^2m_j}
\sum_{k=1}^{N_j}\log\frac{\lvert z-a_{j,k}\rvert}{5}.
\]
The summands are negative.
The line meets $\partial B_2$, where the distance to every centre is at least $1/2$.
There the series is bounded below by $-(\log 10)\sum_{j\ge0}(j+1)^{-2}$.
The decreasing limit is therefore subharmonic.
At every point of $E\cap L$, one term of the inner sum is at most $\log(r_j/5)$ at each stage, so the $j$th contribution is at most $-(j+1)$.
Thus $\psi=-\infty$ on $E\cap L$, proving polarity.

\emph{Construction of the function.}
Set $d_j=\kappa\rho_{j+1}/4$ and $T_j=X_j[d_j]$.
Apply \cref{lem:one-scale} with $\varepsilon=d_j/\rho_j$ to obtain $b_j$, and put
\[
g_j(z)=\sum_{y\in Y_j}b_j\bigl((z-y)/\rho_j\bigr).
\]
These functions are nonnegative and smooth and are plurisubharmonic off $T_j$.
Each has compact support in $B_{3/2}$, since for $j\ge1$ the centres have norm at most $10/9$ and $\rho_j\le1/10$.
We have $g_0\ge1$ on $\overline B_\kappa$.
The key inequality (\cref{fig:iteration}) is
\[
g_{j+1}\ge1\quad\text{on }T_j.
\]
Indeed, every point of $T_j$ is within $2d_j$ of a centre in $Y_{j+1}$, and $2d_j<\kappa\rho_{j+1}$.
The supports of $g_j$ eventually miss each compact subset of $\C^n\setminus E$ because $Y_j\subset X_{j-1}$ for $j\ge1$ and $\rho_j\to0$.
The same holds for $T_j$.

Use the regularized maximum $M$ from the proof of \cref{lem:one-scale} and define
\[
h_0=1+g_0,\qquad A_j=j+3+\sup_{\C^n}h_j,\qquad
h_{j+1}=M(h_j,A_jg_{j+1}).
\]
Each $h_j$ is smooth, bounded, at least one, and equal to one outside $B_{3/2}$.
The sequence is increasing.
By induction $h_j$ is plurisubharmonic off $T_j$.
Indeed, on $T_j$ we have $A_jg_{j+1}\ge h_j+j+3$.
Hence, on a neighbourhood of $T_j$, the second entry exceeds the first by more than one.
There $h_{j+1}=A_jg_{j+1}$, which is plurisubharmonic off $T_{j+1}$.
Off $T_j\cup T_{j+1}$, both entries are plurisubharmonic, so their regularized maximum is plurisubharmonic.
This argument does not require the sets $T_j$ to be nested.

On every relatively compact open subset of $\C^n\setminus E$, the sequence is eventually stationary because $M(s,0)=s$ for $s\ge1$.
Its stationary value is plurisubharmonic there because $T_j$ eventually misses that set.
Hence $u=\lim_j h_j-1$ is smooth and plurisubharmonic on $\C^n\setminus E$.
It is nonnegative, at least one on $\overline B_\kappa$ and zero outside $B_{3/2}$.

Finally, $h_{j+1}\ge A_j$ on $X_j$.
For each $p\in E$ choose $p_j\in X_j$ with $p_j\to p$.
By continuity there are points $x_j$ outside $E$ within $1/(j+1)$ of $p_j$ with $h_{j+1}(x_j)>A_j-1$, since the polar line sections imply that $E$ has empty interior.
Then $x_j\to p$ and $u(x_j)\ge h_{j+1}(x_j)-1\to+\infty$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.25]
  \draw[line width=10pt,gray!30,line cap=round] plot[domain=-3.4:3.4,samples=60] (\x,{0.3*sin(40*\x)});
  \draw[thick] plot[domain=-3.4:3.4,samples=60] (\x,{0.3*sin(40*\x)});
  \foreach \x in {-2.6,-1.3,0,1.3,2.6} {
    \pgfmathsetmacro{\y}{0.3*sin(40*\x)}
    \draw[dashed] (\x,\y) circle (0.8);
    \fill (\x,\y) circle (0.05);
  }
  \draw[gray] (0,0) circle (1.7);
  \foreach \t in {20,70,110,160,200,250,290,340} {
    \draw[very thick] (0,0) ++(\t:1.7) ++(\t+90:0.15) -- ++(\t-90:0.3);
  }
  \node[below] at (0,-0.08) {\small$y$};
  \node[right] at (3.6,0.2) {$X_j$};
  \node[right] at (3.6,-0.35) {$T_j$};
  \node[right] at (1.25,1.55) {\small$y+\rho_{j+1}\partial B_1$};
  \node at (-2.6,1.15) {\small$g_{j+1}\ge1$};
\end{tikzpicture}
\caption{One step of the construction in the proof of \cref{prop:singular-weight}, schematic.
The centres $y\in Y_{j+1}$ lie on $X_j$.
The dashed balls $y+\rho_{j+1}\overline B_\kappa$, where $g_{j+1}\ge1$, cover the neighbourhood $T_j$ of $X_j$ in which $h_j$ can fail to be plurisubharmonic.
For one centre, the sphere $y+\rho_{j+1}\partial B_1$ is shown with its part of $X_{j+1}$, the short thick segments.}\label{fig:iteration}
\end{figure}

\subsection{Failure of extension for one smooth weight}\label{subsec:failure}

We compare the lower bound for a holomorphic function that extends through the compact set with the estimate on a planar domain.

\begin{proposition}\label{prop:failure}
Take $E$, $u$ and $\kappa$ from \cref{prop:singular-weight}, put $D=B_3\setminus E$, and let $\varphi=tu+\lvert z\rvert^2$ with $t>0$.
\begin{enumerate}
\item\label{it:fail-domain} The set $D$ is a domain with envelope of holomorphy $B_3$, and it has property~\OTb.
\item\label{it:fail-lines} For every complex line $L$ meeting $B_\kappa$ there is a holomorphic function $f$ on $D\cap L$ with $\int_{D\cap L}\lvert f\rvert^2e^{-\varphi}\,dV_L<\infty$ that is not the restriction of a holomorphic function on $D$.
\item\label{it:fail-points} There is no constant $C$ such that every $p\in D$ admits a holomorphic function $F$ on $D$ with $F(p)=1$ and $\int_D\lvert F\rvert^2e^{-\varphi}\,dV\le Ce^{-\varphi(p)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:fail-domain}
The line through two distinct points of $D$ meets $D$ in a disc minus a relatively closed polar set, hence in a connected set by \cref{fact:removable}~\ref{it:polar-null}.
Thus $D$ is a domain.
Hartogs' theorem extends every holomorphic function on $D$ to $B_3$.
Since the ball is a domain of holomorphy, it is the envelope of $D$.
The pair $B_3,E$ satisfies \ref{it:bw-form} of \cref{thm:bounded-weights}, so $D$ has property~\OTb.

We first use the weight $tu$ in \ref{it:fail-lines} and \ref{it:fail-points}.
The function $u$ vanishes on the annulus $3/2\le\lvert z\rvert<3$.
This gives a lower bound for the norm of any holomorphic function that extends to $B_3$ and takes the value one at a point of $B_{3/2}$.

\ref{it:fail-points}
Let $p\in D\cap B_{3/2}$, and let $F$ be holomorphic on $D$ with $F(p)=1$.
Its extension to $B_3$ has modulus at least one at some point $z_0\in\partial B_2$ by the maximum principle.
The ball of radius $1/4$ about $z_0$ lies in the annulus.
The mean value inequality there gives
\[
\int_D\lvert F\rvert^2e^{-tu}\,dV
\ge \int_{B(z_0,1/4)}\lvert F\rvert^2\,dV
\ge \mathrm{Vol}(B_{1/4}).
\]
Since $u(p)$ can be arbitrarily large, this rules out an upper bound $C e^{-tu(p)}$ with $C$ independent of $p$.

\ref{it:fail-lines}
Fix a complex line $L$ meeting $B_\kappa$.
The restriction of $u$ to $D\cap L$ is unbounded above.
Indeed, if it were bounded above, it would extend subharmonically across the polar set $E\cap L$ by \cref{fact:removable}~\ref{it:polar-subharmonic}.
The extended function would be zero on $L\cap\partial B_2$ and positive somewhere in $L\cap B_2$, contrary to the maximum principle.

The planar domain $D\cap L$ is pseudoconvex and has diameter at most six.
Choose $p\in D\cap L\cap B_{3/2}$ with $C(1,6)e^{-tu(p)}<\pi/16$.
By \cref{fact:ot} applied on this planar domain, there is a holomorphic function $f$ on $D\cap L$ with $f(p)=1$ and
\[
\int_{D\cap L}\lvert f\rvert^2e^{-tu}\,dV_L
\le C(1,6)e^{-tu(p)}<\frac{\pi}{16}.
\]
If $f$ extended holomorphically to $D$, its extension would extend to $B_3$.
On $L\cap B_2$, the maximum principle would give a point of $L\cap\partial B_2$ where $\lvert f\rvert\ge1$.
The disc in $L$ of radius $1/4$ about that point lies in the annulus.
The mean value inequality on this disc would bound the last integral below by $\pi/16$.

Both failures persist for the weight $\varphi=tu+\lvert z\rvert^2$, because $e^{-9}e^{-tu}\le e^{-\varphi}\le e^{-tu}$ on $B_3$.
In \ref{it:fail-lines}, the same function $f$ has finite norm for $\varphi$, and whether it extends does not involve the weight.
In \ref{it:fail-points}, the lower bound becomes $e^{-9}\mathrm{Vol}(B_{1/4})$, and $Ce^{-\varphi(p)}\le Ce^{-tu(p)}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:separation}]
Take $B=B_3$ and $E$, $u$ from \cref{prop:singular-weight}.
A plurisubharmonic function on $B_3$ is locally bounded above, so $u$ does not extend to $B_3$.
The assertions on the envelope and on property~\OTb\ are \cref{prop:failure}~\ref{it:fail-domain}.
By \cref{prop:failure}~\ref{it:fail-lines}, condition \ref{it:conv-lines} of \cref{thm:converse} fails, so $D$ does not have property~\OT.
\end{proof}

\subsection{Comparison with a smooth torus}\label{subsec:comparison}

Extension of plurisubharmonic functions holds when the removed set is compact and pluripolar or has vanishing $(2n-2)$-dimensional Hausdorff measure, but neither condition is necessary.

\begin{proposition}\label{prop:positive-cases}
Let $D=G\setminus E$ be a domain, where $G\subset\C^n$, $n\ge2$, is a bounded pseudoconvex domain and $E\ne G$ is a relatively closed subset that is polar on complex lines in $G$.
Suppose that one of the following conditions holds.
\begin{enumerate}
\item\label{it:pos-shiffman} The $(2n-2)$-dimensional Hausdorff measure of $E$ is zero.
\item\label{it:pos-cegrell} The set $E$ is compact and pluripolar.
\item\label{it:pos-pluripolar} The set $E$ is pluripolar.
\end{enumerate}
Then $D$ has property~\OT.
In cases \ref{it:pos-shiffman} and \ref{it:pos-cegrell}, every plurisubharmonic function on $D$ extends to $G$, so $\widehat D=G$.
\end{proposition}

\begin{proof}
In cases \ref{it:pos-shiffman} and \ref{it:pos-cegrell}, by \cref{thm:converse}, it suffices to show that every plurisubharmonic function on $D$ extends to $G$.
In case \ref{it:pos-shiffman}, this is a theorem of Shiffman \cite[Theorem~3, ii), p.~338]{Sh72}.
In case \ref{it:pos-cegrell}, we may assume that $E\ne\varnothing$.
By Josefson's theorem \cite[p.~109]{Jo78}, $E$ is then a compact subset of $\{v=-\infty\}$ for a plurisubharmonic function $v$ on $G$ that is not constant.
The assertion is a theorem of Cegrell \cite[Theorem~6.5]{Ce78}.

Case \ref{it:pos-pluripolar} contains case \ref{it:pos-cegrell}, but its proof rests on a preprint.
By \cref{thm:bounded-weights}, $D$ has property~\OTb, so its envelope of holomorphy is the domain $\widehat D\subset G$ of \cref{thm:schlicht}.
By a theorem of Chen and Yang \cite[Theorem~3.8]{CY26}, every plurisubharmonic function on the complement of a relatively closed pluripolar subset of a bounded pseudoconvex domain extends to a plurisubharmonic function on the envelope of holomorphy of this complement.
So every plurisubharmonic function on $D$ extends to $\widehat D$, and \cref{thm:one-weight} gives the estimate \eqref{eq:ot} for every weight.
\end{proof}

\begin{proposition}\label{prop:separating-set}
The compact set $E$ of \cref{prop:singular-weight} is not pluripolar.
It has positive $(2n-2)$-dimensional Hausdorff measure and Hausdorff dimension $2n-2$.
\end{proposition}

\begin{proof}
If $E$ were pluripolar, Josefson's theorem \cite[p.~109]{Jo78} would place it in the $-\infty$ locus of a plurisubharmonic function on $\C^n$ that is not identically $-\infty$.
Its restriction to $B_3$ is locally integrable and takes the value $-\infty$ on $E\ne\varnothing$, so it is nonconstant.
Since $E$ is compact, Cegrell's theorem \cite[Theorem~6.5]{Ce78} would then extend $u$ to $B_3$, contrary to its unboundedness near $E$.

Every complex line meeting $B_\kappa$ meets $E$, by the maximum principle argument in the proof of \cref{prop:failure}~\ref{it:fail-lines}.
The orthogonal projection of $E$ onto any complex hyperplane through zero therefore contains the ball of radius $\kappa$ in that hyperplane.
As the projection is $1$-Lipschitz, $E$ has positive $(2n-2)$-dimensional Hausdorff measure.
By \cref{prop:dimension}, its Hausdorff dimension is exactly $2n-2$.
\end{proof}

\begin{example}[a smooth torus]\label{ex:torus}
Let $B\subset\C^n$ be a ball, $n\ge2$.
There is a smooth compact torus $\Gamma\subset B$ of real dimension $2n-2$ such that $B\setminus\Gamma$ has property~\OT.
The torus is not pluripolar and meets every complex line in a finite set.
\end{example}

\begin{proof}
Coman, Levenberg and Poletsky \cite[Theorem~1.1]{CLP04} constructed a smooth compact torus $\Gamma$ of real dimension $2n-2$ that contains a nonpluripolar subset and meets every analytic disc in a discrete set.
After a translation and a dilation we may assume that $\Gamma\subset B$.
Its intersection with any complex line is finite by compactness.
Hence $B\setminus\Gamma$ is connected, by \cref{fact:removable}~\ref{it:polar-null} applied on the line through any two of its points.

The tangent space to $\Gamma$ cannot be a complex hyperplane at every point.
Otherwise, in a local graph over a complex tangent hyperplane, the differential of the graphing function would be complex linear everywhere.
The graph would be holomorphic and would contain an analytic disc.
Since $\Gamma$ is connected, of real codimension two and of class $C^1$, Karpova's theorem \cite[Theorem~1, p.~36]{Ka91} now gives plurisubharmonic extension across $\Gamma$.
Thus \cref{thm:converse} applies with $G=B$ and $E=\Gamma$.
\end{proof}

In the same ball, we therefore have two compact nonpluripolar sets of Hausdorff dimension $2n-2$ and positive $(2n-2)$-dimensional Hausdorff measure, each with polar sections on every complex line.
Every plurisubharmonic function extends across the torus, whereas the function $u$ does not extend across $E$.

\Cref{tab:extension} collects what we know.
In the third row, \ref{it:form-psh} fails for the ball $G$ and holds for the envelope of holomorphy $G\setminus E$ in its place.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lllll@{}}
\toprule
The set $E$ & Pluripolar & \ref{it:form-psh} & \OT & Source\\
\midrule
$\mathcal H^{2n-2}(E)=0$ & not assumed & yes & yes & \cref{prop:positive-cases}\\
compact and pluripolar & yes & yes & yes & \cref{prop:positive-cases}\\
a hyperplane section of a ball $G$ & yes & no & yes & \cref{ex:hyperplane-in-ball}\\
the torus of \cref{ex:torus} & no & yes & yes & \cref{ex:torus}\\
the set of \cref{thm:separation} & no & no & no & \cref{prop:separating-set}\\
\bottomrule
\end{tabular}
\caption{The requirement \ref{it:form-psh} for the pair $G,E$ and property~\OT\ of $G\setminus E$, for a bounded pseudoconvex domain $G\subset\C^n$, $n\ge2$, and a relatively closed set $E\ne G$ that is polar on complex lines in $G$. Here $\mathcal H^{2n-2}$ is the $(2n-2)$-dimensional Hausdorff measure, which is positive for the sets in the last three rows.}\label{tab:extension}
\end{table}

These results do not decide which removed sets admit extension.

\begin{question}\label{q:geometric}
Let $D=G\setminus E$ be a domain, where $G\subset\C^n$, $n\ge2$, is a bounded pseudoconvex domain and $E\ne G$ is a relatively closed subset that is polar on complex lines in $G$.
For which $E$ does every plurisubharmonic function on $G\setminus E$ extend to a plurisubharmonic function on $G$?
\end{question}

By \cref{thm:converse}, these are the sets $E$ for which $G\setminus E$ has property~\OT\ and $G$ is its envelope of holomorphy.
Chen and Yang give a removed set that is not pluripolar for which plurisubharmonic functions extend to the envelope of holomorphy, and a compact removed set of measure zero for which they do not \cite[Proposition~3.9 and the proof of Proposition~3.11]{CY26}; neither set is polar on complex lines.
\Cref{ex:torus,prop:separating-set} show that extension is equivalent neither to pluripolarity of $E$ nor to the vanishing of its $(2n-2)$-dimensional Hausdorff measure.
\section{Examples}\label{sec:examples}

The class of domains with property~\OT\ is strictly larger than the class of complete K\"ahler domains and is not invariant under biholomorphic maps.
In dimension at least three, extension from hyperplanes does not suffice, and the removed set can contain a whole section by a complex line.
We write $(z,w)$ for the coordinates of $\C^2$ and $\Delta$ for the open unit disc in $\C$.

\begin{proposition}\label{prop:class}
Let $n\ge2$, and consider bounded domains in $\C^n$.
\begin{enumerate}
\item\label{it:class-size} If $D=G\setminus E$ satisfies condition \ref{it:conv-form} of \cref{thm:converse}, then $E$ has Lebesgue measure zero and Hausdorff dimension at most $2n-2$. The $(2n-2)$-dimensional Hausdorff measure of $E$ can be positive.
\item\label{it:class-nonpluripolar} In \ref{it:class-size}, the set $E$ can be compact and not pluripolar.
\item\label{it:class-inclusions} Every pseudoconvex domain admits a complete K\"ahler metric. Every domain with a complete K\"ahler metric has property~\OT, and the set $E$ of \cref{thm:converse} is then pluripolar. Every domain with property~\OT\ has property~\OTb. None of the three converses holds, and $E$ need not be pluripolar for a domain with property~\OT.
\item\label{it:class-invariance} Property~\OT\ and property~\OTb\ are not invariant under biholomorphic maps.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:class-size} This is \cref{cor:size}.

\ref{it:class-nonpluripolar} The torus of \cref{ex:torus} is such a set.

\ref{it:class-inclusions} Pseudoconvex domains admit complete K\"ahler metrics by a theorem of Grauert \cite[Satz~7]{Gr56}, and a ball minus a point, which is not pseudoconvex, admits a complete K\"ahler metric \cite[Satz~A]{Gr56}.
Domains with complete K\"ahler metrics have property~\OT\ by \cite[Theorem~1.1]{A26}, which holds with every constant that is valid in \cref{fact:ot}.
For such a domain, the set $E=\widehat D\setminus D$ is pluripolar by \cite[Theorem~1.2 and Corollary~1.3]{A26}.
The domain $D_1\times\Delta^{n-2}$ has property~\OT\ and admits no complete K\"ahler metric, by \cref{ex:slit} and the paragraph after its proof.
Its set $E=\gamma\times\Delta^{n-2}$ is pluripolar, because it lies in the zero set of $w-z^2$.
For the ball minus the torus of \cref{ex:torus}, the set $E$ is not pluripolar.
Property~\OT\ implies property~\OTb\ by definition, and the domain of \cref{thm:separation} shows that the converse fails.

\ref{it:class-invariance} For $n=2$, this is \cref{ex:slit}, where $D_0$ does not have property~\OTb\ and $D_1=S(D_0)$ has property~\OT.
For $n\ge3$, consider $D_0\times\Delta^{n-2}$ and $D_1\times\Delta^{n-2}$.
The function $f$ of \cref{ex:slit}~\ref{it:slit-straight} is square integrable on the section of $D_0\times\Delta^{n-2}$ by the line $\{w=0\}\times\{0\}$.
A holomorphic extension of $f$ to $D_0\times\Delta^{n-2}$ would restrict to one on $D_0\times\{0\}$.
So $D_0\times\Delta^{n-2}$ does not have property~\OTb, and its image $D_1\times\Delta^{n-2}$ under $S\times\mathrm{id}$ has property~\OT\ by the paragraph after the proof of \cref{ex:slit}.
\end{proof}

\begin{example}[a slit, straight and bent]\label{ex:slit}
Let $I=[-\tfrac12,\tfrac12]$ and $S(z,w)=(z,w+z^2)$, and put
\[
D_0=\Delta^2\setminus(I\times\{0\}),\qquad G_1=S(\Delta^2),\qquad\gamma=\{(t,t^2):t\in I\},\qquad D_1=S(D_0)=G_1\setminus\gamma
\]
(\cref{fig:slit}).
These sets have the following properties.
\begin{enumerate}
\item\label{it:slit-domains} The sets $D_0$ and $D_1$ are biholomorphic bounded domains, and neither admits a complete K\"ahler metric.
\item\label{it:slit-bent} The domain $D_1$ has property~\OT.
\item\label{it:slit-straight} There is a holomorphic function $f$ on $D_0\cap\{w=0\}$ with $\int_{D_0\cap\{w=0\}}\lvert f\rvert^2\,dV_{\{w=0\}}<\infty$ that is not the restriction of a holomorphic function on $D_0$. In particular, $D_0$ does not have property~\OTb.
\item\label{it:slit-one-line} Let $H$ be a point of $D_0$ or a complex line other than $\{w=0\}$ that meets $D_0$, and let $\varphi$ be a plurisubharmonic function on $D_0$. Then every holomorphic function $f$ on $D_0\cap H$ with $\int_{D_0\cap H}\lvert f\rvert^2e^{-\varphi}\,dV_H<\infty$ has a holomorphic extension $F$ to $D_0$ with the estimate \eqref{eq:ot} for $D=D_0$.
\end{enumerate}
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.1cm,y=1.35cm]
  \draw (-1,-1) rectangle (1,1);
  \draw[dashed] (-1.2,0) -- (1.2,0);
  \draw[line width=2pt] (-0.5,0) -- (0.5,0);
  \node[above] at (0,0.05) {$I\times\{0\}$};
  \node[right] at (1.2,0) {$w=0$};
  \node at (-0.75,0.72) {$D_0$};
  \begin{scope}[shift={(3.6,-0.45)}]
    \draw plot[domain=-1:1,samples=41] (\x,{\x*\x-1});
    \draw plot[domain=-1:1,samples=41] (\x,{\x*\x+1});
    \draw (-1,0) -- (-1,2);
    \draw (1,0) -- (1,2);
    \draw[line width=2pt] plot[domain=-0.5:0.5,samples=31] (\x,{\x*\x});
    \draw[dashed] (-1.25,0.245) -- (1.25,-0.005);
    \draw[fill=white] (-0.4,0.16) circle (2pt);
    \draw[fill=white] (0.3,0.09) circle (2pt);
    \node[right] at (1.25,0) {$L$};
    \node[above] at (0.5,0.27) {$\gamma$};
    \node at (-0.75,1.15) {$D_1$};
  \end{scope}
  \draw[->,>=stealth] (1.75,0.6) -- node[above] {$S$} (2.3,0.6);
\end{tikzpicture}
\caption{The real points of $D_0$ (left) and of $D_1=S(D_0)$ (right), schematic.
The complex line $\{w=0\}$ contains the slit $I\times\{0\}$, but every complex line $L$ meets the arc $\gamma$ in at most two points.}\label{fig:slit}
\end{figure}

\begin{proof}
The map $S$ is a polynomial automorphism of $\C^2$ with inverse $(z,w)\mapsto(z,w-z^2)$, and $S(I\times\{0\})=\gamma$.
The set $I\times\{0\}$ is compact with connected complement in $\Delta^2$, so $D_0$ and $D_1$ are domains.
The bounded domain $G_1$ is pseudoconvex, because it is biholomorphic to $\Delta^2$.

We first show that plurisubharmonic functions on $D_0$ and on $D_1$ extend to $\Delta^2$ and to $G_1$, respectively.
The arc $\gamma$ and the slit $I\times\{0\}$ have finite length, so their two-dimensional Hausdorff measure is zero, and the assertion is Shiffman's theorem \cite[Theorem~3, ii), p.~338]{Sh72}.

\ref{it:slit-domains} By \cite[Example~8.1]{A26} with $r=\tfrac12$, $D_0$ admits no complete K\"ahler metric.
The pullback under $S\colon D_0\to D_1$ of a complete K\"ahler metric on $D_1$ would be a complete K\"ahler metric on $D_0$.

\ref{it:slit-bent} A complex line $\{\alpha z+\beta w=c\}$, $(\alpha,\beta)\ne0$, meets $\gamma$ in the points $(t,t^2)$ with $t\in I$ and $\alpha t+\beta t^2=c$, of which there are at most two.
So $\gamma$ is polar on complex lines in $G_1$.
Since plurisubharmonic functions on $D_1$ extend to $G_1$, condition \ref{it:conv-form} of \cref{thm:converse} holds with $G=G_1$ and $E=\gamma$.

\ref{it:slit-straight} The function $f$ of \cite[Example~8.1]{A26} with $r=\tfrac12$ has this property.
Hence $D_0$ does not have property~\OTb, because this property contains the extension from complex lines for the weight $0$.

\ref{it:slit-one-line} Let $\widehat\varphi$ be the plurisubharmonic extension of $\varphi$ to $\Delta^2$.
The proof of \cref{lem:transfer} applies to $H$ with $D_0$ and $\Delta^2$ in place of $D$ and $G$.
Indeed, $D_0$ and $\Delta^2$ have the same diameter.
If $H$ is a line, then $\Delta^2\cap H$ is connected and meets $I\times\{0\}$ in at most one point, and \cref{fact:removable}~\ref{it:polar-holomorphic} replaces \cref{prop:sections}.
\end{proof}

The product $D_1\times\Delta^{n-2}$ in \cref{tab:classes} also has property~\OT\ and admits no complete K\"ahler metric for $n\ge3$.
Indeed, such a metric would restrict to one on the closed submanifold $D_1\times\{0\}$.
To verify property~\OT, consider the removed set $\gamma\times\Delta^{n-2}$ in $G_1\times\Delta^{n-2}$.
If the projection of a complex line onto the first two coordinates is constant, each component of the section lies in the removed set or misses it.
Otherwise the projection maps the line bijectively onto a line in $\C^2$, which meets $\gamma$ in at most two points.
The removed set has real dimension $2n-3$, so \cref{prop:positive-cases}~\ref{it:pos-shiffman} applies.

For $n=2$, condition \ref{it:conv-lines} of \cref{thm:converse} cannot be weakened by leaving out one complex line.
Indeed, for every complex line $L$ in $\C^2$, an affine image of $D_0$ satisfies the condition on all other lines but not on $L$, even for the weight $0$.

\begin{remark}[Bergman kernels of the sections of $D_0$]\label{rem:slit-kernels}
The line $\{w=0\}$ also shows that \cref{cor:fibre-kernels} needs its hypothesis.
The slit does not change the Bergman kernel of the bidisc, by Hartogs' theorem and because the slit has measure zero.
But the conclusion of \cref{cor:fibre-kernels} fails on $D_0$ for the weight $0$, after interchanging the coordinates, with $w$ as the parameter.
The sections $(D_0)_w=\{z:(z,w)\in D_0\}$ are $\Delta$ for $w\ne0$ and $\Delta\setminus I$ for $w=0$.
Restriction embeds the Bergman space of $\Delta$ isometrically into that of $\Delta\setminus I$, and the image is a closed subspace.
It is a proper subspace, because the function $f$ of \cref{ex:slit}~\ref{it:slit-straight} is not in it: an extension of $f$ to $\Delta$, as a function of $z$ alone, would be holomorphic on $D_0$.
Let $g$ be a unit vector orthogonal to the image, and choose $a\in\Delta\setminus I$ with $g(a)\ne0$.
On the orthogonal sum of the image and $\C g$, the squared norm of the evaluation at $a$ is the sum of its squared norms on the two summands.
Hence
\[
K_{\Delta\setminus I,0}(a)\ge K_{\Delta,0}(a)+\lvert g(a)\rvert^2>K_{\Delta,0}(a) .
\]
So the function $w\mapsto\log K_{(D_0)_w,0}(a)$ on $\Delta$ is constant outside $0$ and strictly larger at $0$.
It violates the mean value inequality at $0$ and is not subharmonic.
On $D_1$, \cref{cor:fibre-kernels} applies to the sections in every direction.
\end{remark}

\begin{lemma}\label{lem:cantor}
Put $l_m=e^{-(3/2)^m}$ for $m\ge1$.
Let $\Lambda_0=[0,1]$, and for $m\ge1$ let $\Lambda_m$ be obtained from $\Lambda_{m-1}$ by replacing each of its $2^{m-1}$ intervals by its two end intervals of length $l_m$.
Put $\Lambda=\bigcap_m\Lambda_m\subset\R$.
\begin{enumerate}
\item\label{it:cantor-polar} The set $\Lambda$ is compact and not polar.
\item\label{it:cantor-image} Let $j\ge1$ be an integer, let $\delta,M>0$, and let $\Phi$ be a map from a subset $Q$ of $\Lambda^j\subset\R^j$ to $\C$ with $\lvert\Phi(p)-\Phi(q)\rvert\le M\lvert p-q\rvert$ for all $p,q\in Q$ with $\lvert p-q\rvert<\delta$. Then $\Phi(Q)$ has area zero.
\end{enumerate}
\end{lemma}

\begin{proof}
The construction is possible, because $2l_1<1$ and $2l_{m+1}/l_m=2e^{-(3/2)^m/2}\le2e^{-3/4}<1$ for $m\ge1$.
The gap between the two intervals of $\Lambda_{m+1}$ in an interval of $\Lambda_m$ has length $g_m=l_m-2l_{m+1}\ge(1-2e^{-3/4})\,l_m$ for $m\ge1$, and $g_0=1-2l_1>0$.

\ref{it:cantor-polar} Let $\nu$ be the probability measure on $\Lambda$ that gives mass $2^{-m}$ to each interval of $\Lambda_m$.
For $m\ge0$, consider the pairs $(x,x')\in\Lambda\times\Lambda$ that lie in one interval of $\Lambda_m$ and in different intervals of $\Lambda_{m+1}$.
They satisfy $\lvert x-x'\rvert\ge g_m$, and the set of these pairs has $\nu\times\nu$-measure $2^m\cdot2\cdot2^{-2m-2}=2^{-m-1}$.
These sets cover the complement of the diagonal, which has measure zero because $\nu$ has no atoms.
Hence, with a constant $c$,
\[
\iint\log\frac1{\lvert x-x'\rvert}\,d\nu(x)\,d\nu(x')\le\sum_{m\ge0}2^{-m-1}\log\frac1{g_m}\le c+\sum_{m\ge1}2^{-m-1}\Bigl(\frac32\Bigr)^m<\infty .
\]
So $\nu$ has finite logarithmic energy, and $\Lambda$ is not polar by \cref{fact:energy}.

\ref{it:cantor-image} Take $m$ so large that $l_m\sqrt j<\delta$.
The set $\Lambda^j$ is covered by $2^{jm}$ cubes of side $l_m$, and the image of the part of $Q$ in one cube has diameter at most $M\sqrt j\,l_m$.
So the area of $\Phi(Q)$ is at most
\[
\pi M^2j\,2^{jm}l_m^2=\pi M^2j\exp\bigl(jm\log2-2(3/2)^m\bigr) ,
\]
which tends to zero as $m\to\infty$.
\end{proof}

\begin{lemma}\label{lem:thin-projections}
Let $B\subset\C^2$ be an open ball and $K\subset B$ a compact set that meets every complex line in a finite set.
Suppose that $p(K)$ has area zero for every linear map $p\colon\C^2\to\C$ of rank one.
Then $K$ has measure zero, $B\setminus K$ is connected, and every plurisubharmonic function on $B\setminus K$ extends to a plurisubharmonic function on $B$.
\end{lemma}

\begin{proof}
The slices of $K$ by parallel complex lines are finite, so $K$ has measure zero by Fubini's theorem.
Let $x,x'\in B\setminus K$ be two distinct points.
Almost every complex line parallel to the line through $x$ and $x'$ does not meet $K$, and the lines close to it meet small balls around both points.
So $B\setminus K$ is connected.

Put $D=B\setminus K$.
Finite sets are polar, so $K$ is polar on complex lines in $B$.
By \cref{thm:bounded-weights}, $D$ has property~\OTb.
By Hartogs' theorem, every holomorphic function on $D$ extends to $B$, so $\widehat D=B$.
By \cref{lem:bounded-psh}, it suffices to show that every plurisubharmonic function $\varphi$ on $D$ is locally bounded above near every point $s\in K$.

Take the discs $\Delta_y$, $\lvert y\rvert\le\varepsilon$, in the direction $e$ and the cylinder $N_s$ of \cref{lem:cylinder}~\ref{it:cyl-discs} with $H=\C^2$, and let $M$ be a finite upper bound of $\varphi$ on the union of the circles $\partial\Delta_y$.
The image of $K$ under a linear map with kernel $\C e$ has area zero, so for almost every $y$ with $\lvert y\rvert<\varepsilon$ the disc $\Delta_y$ does not meet $K$.
Then $\varphi$ is subharmonic on a neighbourhood of $\Delta_y$ in its complex line, and $\varphi\le M$ on $\Delta_y$ by the maximum principle.
So $\varphi\le M$ almost everywhere on $N_s$.
By the mean value inequality, $\varphi\le M$ on $N_s\cap D$.
\end{proof}

\begin{example}[a removed set that is not pluripolar]\label{ex:nonpluripolar}
There is a compact set $K\subset\C^2$ that is not pluripolar and meets every complex line in at most two points, such that for every open ball $B\supset K$ the domain $D=B\setminus K$ has the following properties.
\begin{enumerate}
\item\label{it:np-extension} The domain $D$ has property~\OT, and $\widehat D=B$.
\item\label{it:np-kahler} The domain $D$ admits no complete K\"ahler metric.
\end{enumerate}
\end{example}

\begin{proof}[Construction and proof]
We map the product of two Cantor sets by a polynomial automorphism so that no three points of the image lie on a complex line.
Let $\Lambda$ be the set of \cref{lem:cantor} and $K_0=\Lambda\times\Lambda\subset\R^2\subset\C^2$.

\emph{The set $K_0$ is not pluripolar.}
By Josefson's theorem \cite[p.~109]{Jo78}, a pluripolar subset of $\C^2$ is contained in $\{u=-\infty\}$ for a plurisubharmonic function $u\not\equiv-\infty$ on $\C^2$.
Let $u$ be plurisubharmonic on $\C^2$ with $u=-\infty$ on $K_0$.
For $z\in\Lambda$, the function $u(z,\cdot)$ is subharmonic, and it is $-\infty$ on the set $\Lambda$, which is not polar.
So $u=-\infty$ on $\Lambda\times\C$.
Then for every $w\in\C$ the function $u(\cdot,w)$ is $-\infty$ on $\Lambda$, so $u$ is identically $-\infty$.
Hence $K_0$ is not pluripolar.

\emph{The set $K$.}
Let $\Psi(z,w)=(z+iw,w)$.
Then $\Psi(K_0)=\{(x+iy,y):x,y\in\Lambda\}$.
On this set, the first coordinate $\zeta$ is injective, and the second coordinate is $\operatorname{Im}\zeta$.
For $\tau\in\C$ let $\Sigma_\tau(\zeta,w)=(\zeta,w+\tau\zeta^2)$ and $K_\tau=\Sigma_\tau(\Psi(K_0))$.
A complex line on which $\zeta$ is constant meets $K_\tau$ in at most one point.
Consider three distinct points of $K_\tau$.
Their first coordinates $\zeta_1,\zeta_2,\zeta_3$ are distinct.
The points lie on a complex line $\{w=\alpha\zeta+\beta\}$ if and only if the second divided difference of their second coordinates vanishes, that is,
\begin{equation}\label{eq:divided-difference}
\sum_{i=1}^3\frac{\operatorname{Im}\zeta_i}{\prod_{l\ne i}(\zeta_i-\zeta_l)}+\tau=0 ,
\end{equation}
because the second divided difference of $\zeta^2$ is $1$ and that of an affine function is $0$.

The sum in \eqref{eq:divided-difference} is a function $\Phi$ of the six real coordinates of the three corresponding points of $K_0$.
It is defined on the set $Q\subset\Lambda^6$ of triples of distinct points.
For $\eta>0$, let $Q_\eta$ be the set of triples with mutual distances at least $\eta$.
On the compact set $Q_\eta$, $\Phi$ is the restriction of a smooth function on a neighbourhood, so it satisfies the hypothesis of \cref{lem:cantor}~\ref{it:cantor-image}, and $\Phi(Q_\eta)$ has area zero.
Hence $\Phi(Q)=\bigcup_{j\ge1}\Phi(Q_{1/j})$ has area zero.
Fix $\tau$ with $-\tau\notin\Phi(Q)$ and put $K=K_\tau$.
Then every complex line meets $K$ in at most two points.
Since $K$ is the image of $K_0$ under the polynomial automorphism $\Sigma_\tau\circ\Psi$ of $\C^2$, it is compact and not pluripolar.

\ref{it:np-extension} For every linear map $p\colon\C^2\to\C$, the map $p\circ\Sigma_\tau\circ\Psi$ is Lipschitz on $K_0=\Lambda^2$, so $p(K)$ has area zero by \cref{lem:cantor}~\ref{it:cantor-image}.
By \cref{lem:thin-projections}, $D$ is a domain, and every plurisubharmonic function on $D$ extends to $B$.
Finite sets are polar, so condition \ref{it:conv-form} of \cref{thm:converse} holds with $G=B$ and $E=K$, and $\widehat D=B$ by \cref{thm:converse}.

\ref{it:np-kahler} Suppose that $D$ admits a complete K\"ahler metric.
By \cite[Theorem~1.2 and Corollary~1.3]{A26}, there is exactly one pseudoconvex domain that contains $D$ and to which all holomorphic functions on $D$ extend, and its difference with $D$ is pluripolar.
This domain is $B$, so $K=B\setminus D$ is pluripolar, a contradiction.
\end{proof}

\begin{example}[hyperplanes do not suffice for $n\ge3$]\label{ex:hyperplanes}
Let $n\ge3$, let $B\subset\C^n$ be the open unit ball, and put $D=\{x\in B:\lvert x\rvert>\tfrac12\}$.
Let $H$ be a complex hyperplane that meets $D$.
We show that every holomorphic function on $D\cap H$ is the restriction of a holomorphic function on $D$.
The set $B\cap H$ is a ball of dimension $n-1\ge2$, and $(B\setminus D)\cap H$ is a compact convex subset of it, possibly empty.
Hence its complement $D\cap H$ is connected.
By Hartogs' theorem, a holomorphic function on $D\cap H$ extends to $B\cap H$.
Since $B\cap H$ is a closed complex submanifold of the Stein manifold $B$, the extension is the restriction of a holomorphic function on $B$ by Cartan's Theorem~B.

But $\widehat D=B$ by Hartogs' theorem, and $B\setminus D$ has positive measure.
By \cref{thm:schlicht}~\ref{it:sch-null}, $D$ does not have property~\OTb.
The same argument applies to complex affine subspaces of every dimension from $2$ to $n-1$.
\end{example}

\begin{example}[a removed hyperplane]\label{ex:hyperplane-in-ball}
Let $n\ge2$, let $B\subset\C^n$ be an open ball with centre $0$, and put $D=B\setminus\{z_1=0\}$.
Condition \ref{it:bw-form} of \cref{thm:bounded-weights} holds for two pairs $G$, $E$.
The first is $G=D$ and $E=\varnothing$, because $D$ is pseudoconvex.
The second is $G=B$ and $E=B\cap\{z_1=0\}$.
Indeed, the section of $B$ by a complex line in the hyperplane $\{z_1=0\}$ lies in $E$, and every other complex line meets $E$ in at most one point.
The second pair does not satisfy \ref{it:form-psh} of \cref{thm:converse}, because the plurisubharmonic function $-\log\lvert z_1\rvert$ on $D$ is unbounded above near every point of $E$.
The first pair satisfies it, in accordance with the uniqueness in \cref{thm:converse}.
\end{example}

\begin{example}[a removed complex line]\label{ex:line-in-ball}
Let $n\ge3$, let $B\subset\C^n$ be an open ball and $L_0$ a complex line through its centre.
The domain $D=B\setminus L_0$ satisfies condition \ref{it:conv-form} of \cref{thm:converse} with $G=B$ and $E=B\cap L_0$, so $E$ contains the whole section of $G$ by $L_0$.
Indeed, every other complex line meets $L_0$ in at most one point.
Plurisubharmonic functions on $D$ extend to $B$ by a theorem of Grauert and Remmert, because $E$ is a closed analytic subset of codimension at least two (see \cite[p.~310]{Ce78}).
\end{example}

In contrast, let $n=2$, and let $D=G\setminus E$ be as in condition \ref{it:conv-form} of \cref{thm:converse}.
Then every component $V$ of a section $G\cap L$ by a complex line $L$ meets $D$, so the alternative $V\subset E$ of \cref{def:polar-on-lines} does not occur.
Indeed, let $L=\{\ell=0\}$ with an affine function $\ell$.
Since $G$ is pseudoconvex, by Cartan's Theorem~B there is a holomorphic function $h$ on $G$ with $h=1$ on $V$ and $h=0$ on $(G\cap L)\setminus V$.
The function $h/\ell$ is holomorphic on $G\setminus V$.
If $V\subset E$, then $h/\ell$ is holomorphic on $D$, and it extends to a holomorphic function $g$ on $G$ by \cref{thm:converse}.
Then $g\ell=h$ on $G$, which gives $0=1$ on $V$.
\appendix
\section{Formalization}\label{sec:formalization}

\Cref{thm:converse,thm:bounded-weights,thm:separation,thm:one-weight} are proved in Lean~4 with Mathlib.
The files are in the library \texttt{OTConverse} of the public repository \cite{LeanRepo}.
\Cref{tab:lean} gives the names in the namespace \texttt{OTConverse}.

\begin{table}[ht]
\centering
\caption{Statements and their Lean proofs. File names are relative to \texttt{OTConverse/}.}\label{tab:lean}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & File & Theorem\\
\midrule
\Cref{thm:converse} & \texttt{MainTheorems.lean} & \texttt{converse}\\
\Cref{thm:bounded-weights} & \texttt{MainTheorems.lean} & \texttt{boundedWeights}\\
\Cref{thm:separation} & \texttt{MainTheorems.lean} & \texttt{separation}\\
\Cref{fact:ot} & \texttt{Basic/Constant.lean} & \texttt{isOTConstant\_otConstant}\\
\Cref{thm:schlicht} & \texttt{Envelope/Existence.lean} & \texttt{envelope\_of\_lines}\\
& \texttt{Envelope/Existence.lean} & \texttt{extensionRegion\_subset\_closure}\\
& \texttt{Sections/Transfer.lean} & \texttt{Presentation.null}\\
\Cref{thm:one-weight} & \texttt{Weights/Equivalence.lean} & \texttt{oneWeight}\\
\bottomrule
\end{tabular}
\end{table}

The hypothesis \texttt{IsBoundedDomain} says that $D$ is open, connected, nonempty and bounded.
In the Lean versions of \cref{thm:converse,thm:bounded-weights,thm:one-weight}, the ambient space is a finite-dimensional complex inner product space of dimension at least two.
We parametrize each complex affine subspace by an affine isometry.
If the subspace is a point, we give it unit mass.
The convention on identically $-\infty$ weights agrees with \cref{subsec:weights}.

The predicate \texttt{IsOTConstant} expresses the requirements on $C(k,\delta)$ in \cref{fact:ot}.
The proofs work for every such choice.
The formal proof of \cref{fact:ot} gives the choice
\[
C(k,\delta)=\bigl(16\pi\max(1,\delta)^2\bigr)^k .
\]
In the Lean statements, the envelope of $D$ is a connected pseudoconvex open set that contains $D$ and to which all holomorphic functions on $D$ extend.
The file \texttt{Envelope/Universal.lean} proves that it has the universal property among Riemann domains.
For \cref{thm:separation}, the formal proof constructs a smooth plurisubharmonic function that is positive at the origin and zero on the sphere of radius two.
The submean inequality rules out extension to the ball of radius three.
This argument does not require the assertion of \cref{prop:singular-weight} about unboundedness.

This formalization shares definitions and analytic lemmas with the formalization of \cite{A26}.
The repository also includes the parts of two other Lean libraries, PaperLib and TauCeti, that the proofs use; the file \texttt{vendor/README.md} gives their sources.
It uses Lean~4.37.0 and Mathlib at revision \texttt{b19a33db3379}.
The files contain no \texttt{sorry} and declare no new axioms.
The proofs depend only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Only the statements in \cref{tab:lean} are formalized.
In particular, \cref{cor:fibre-kernels}, \cref{rem:slit-kernels}, the results of \cref{sec:removed-set,sec:test-weight}, the comparison in \cref{subsec:comparison} and the examples of \cref{sec:examples} are not.


\begin{thebibliography}{99}
\bibitem{A26} R. Adachi, \emph{The Ohsawa--Takegoshi extension theorem on bounded complete K\"ahler domains}, hexagon:2612.07121v2 (2026).
\bibitem{LeanRepo} R. Adachi, \emph{$L^2$ extension in Lean}, version ba3c269 (2026). Source code, \url{https://github.com/callitanything/l2-extension-lean/tree/ba3c269c965a908d22f92e61e6554ca7d7aec85b}.
\bibitem{Be06} B. Berndtsson, \emph{Subharmonicity properties of the Bergman kernel and some other functions associated to pseudoconvex domains}, Ann. Inst. Fourier (Grenoble) 56 (2006), no.~6, 1633--1662; arXiv:math/0505469v1. Numbers refer to the arXiv version.
\bibitem{Bj06} A. Bj\"orn, \emph{Removable singularities for weighted Bergman spaces}, Czechoslovak Math. J. 56 (2006), 179--227.
\bibitem{Ce78} U. Cegrell, \emph{Removable singularities for plurisubharmonic functions and related problems}, Proc. London Math. Soc. (3) 36 (1978), 310--336.
\bibitem{CWW14} B.-Y. Chen, J. Wu and X. Wang, \emph{Ohsawa--Takegoshi type theorem and extension of plurisubharmonic functions}, Math. Ann. 362 (2015), 305--319; arXiv:1407.2339v1. Numbers refer to the arXiv version.
\bibitem{CY26} B.-Y. Chen and C.-W. Yang, \emph{On the zero-order Bergman theory}, arXiv:2612.16529v1.
\bibitem{CLP04} D. Coman, N. Levenberg and E. A. Poletsky, \emph{Smooth submanifolds intersecting any analytic curve in a discrete set}, Math. Ann. 332 (2005), no.~1, 55--65; arXiv:math/0402379v1. Numbers refer to the arXiv version.
\bibitem{Dem} J.-P. Demailly, \emph{Complex analytic and differential geometry}, version of June 21, 2012, \url{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf}.
\bibitem{DNW21} F. Deng, J. Ning and Z. Wang, \emph{Characterizations of plurisubharmonic functions}, Sci. China Math. 64 (2021), no.~9, 1959--1970; arXiv:1910.06518v2. Numbers refer to the arXiv version.
\bibitem{ETX25} P. Ebenfelt, J. N. Treuer and M. Xiao, \emph{Domains with Bergman metrics of constant curvature and Bergman-negligible subsets}, J. Lond. Math. Soc. (2) 114 (2026), no.~2, Paper No.~e70678; arXiv:2502.15089v2. Numbers refer to the arXiv version.
\bibitem{Gr56} H. Grauert, \emph{Charakterisierung der Holomorphiegebiete durch die vollst\"andige K\"ahlersche Metrik}, Math. Ann. 131 (1956), 38--75.

\bibitem{GL18} Q. Guan and Z. Li, \emph{A characterization of regular points by Ohsawa--Takegoshi extension theorem}, J. Math. Soc. Japan 70 (2018), 403--408; arXiv:1603.02887v1. Numbers refer to the arXiv version.
\bibitem{HI21} G. Hosono and T. Inayama, \emph{A converse of H\"ormander's $L^2$-estimate and new positivity notions for vector bundles}, Sci. China Math. 64 (2021), 1745--1756; arXiv:1901.02223v1.
\bibitem{JP00} M. Jarnicki and P. Pflug, \emph{Extension of holomorphic functions}, de Gruyter Expositions in Mathematics 34, Walter de Gruyter, Berlin, 2000.
\bibitem{JP13} M. Jarnicki and P. Pflug, \emph{A note on envelopes of holomorphy}, J. Geom. Anal. 25 (2015), 1175--1184. Section numbers refer to arXiv:1302.2220v1.
\bibitem{Jo78} B. Josefson, \emph{On the equivalence between locally polar and globally polar sets for plurisubharmonic functions on $\mathbb{C}^n$}, Ark. Mat. 16 (1978), 109--115.
\bibitem{Ka91} N. G. Karpova, \emph{Removal of singularities of plurisubharmonic functions}, Mat. Zametki 49 (1991), no.~3, 35--40 (Russian).
\bibitem{LZ24a} Z. Liu and X. Zhang, \emph{A new characterization of $L^2$-domains of holomorphy with null thin complements via $L^2$-optimal conditions}, J. Geom. Anal. 34 (2024), no.~9, Paper No.~288; arXiv:2401.05082v3. Numbers refer to the arXiv version.

\bibitem{LZ24b} Z. Liu and X. Zhang, \emph{Skoda's $L^2$ division theorem for $L^2$-optimal pairs}, arXiv:2411.15670v2.
\bibitem{Ma95} P. Mattila, \emph{Geometry of sets and measures in Euclidean spaces. Fractals and rectifiability}, Cambridge Studies in Advanced Mathematics 44, Cambridge University Press, Cambridge, 1995.
\bibitem{Oh20} T. Ohsawa, \emph{A survey on the $L^2$ extension theorems}, J. Geom. Anal. 30 (2020), no.~2, 1366--1395.
\bibitem{PZ00} P. Pflug and W. Zwonek, \emph{$L^2_h$-domains of holomorphy and the Bergman kernel}, Studia Math. 151 (2002), no.~2, 99--108; arXiv:math/0012187v1. Numbers and pages refer to the arXiv version.
\bibitem{Ra95} T. Ransford, \emph{Potential theory in the complex plane}, London Math. Soc. Stud. Texts 28, Cambridge University Press, Cambridge, 1995.
\bibitem{Sh72} B. Shiffman, \emph{Extension of positive line bundles and meromorphic maps}, Invent. Math. 15 (1972), 332--347.
\end{thebibliography}
\end{document}